\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Affine correlations with arbitrary weights on large prime factors},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\bZ}{\widehat{\Z}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cM}{\mathcal M}
\newcommand{\cD}{\mathcal D}
\newcommand{\conj}{\mathcal C}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\ph}{\operatorname{ph}}
\newcommand{\cK}{\mathcal K}
\newcommand{\cA}{\mathcal A}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\bB}{\mathcal B}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cN}{\mathcal N}
\newcommand{\bft}{\mathbf t}
\begin{document}
\begin{center}
{\LARGE\bfseries Affine correlations with arbitrary weights\\[3pt]
on large prime factors\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
For fixed integral forms $L_j(n)=a_jn+b_j$ with positive
slopes and distinct roots, consider ordinary correlations
on $[X,2X]$. At each site we apply a multiplicative function
to the part of $L_j(n)$ supported on primes up to $y_j$
and an arbitrary weight to the remaining cofactor. All
functions are bounded by one and may vary with $X$.
How slowly can the thresholds grow if a large correlation
is to force simultaneous Dirichlet and Archimedean twists?

Assuming the generalized Riemann hypothesis for Dirichlet
$L$-functions, we propose a proof that $y_j\to\infty$ at
each site suffices. We characterize when weights giving a
large sum on a progression of bounded step exist.
The criterion includes a one-variable mean which can vanish
even for a fixed completely multiplicative phase. We express
this obstruction in terms of prime values and show that
a finite list of frequencies suffices to detect a maximum
bounded away from zero. These one-variable results are
unconditional, as is the construction of unrestricted weights
from the criterion when all $y_j=X^{o(1)}$.

For a formula with prescribed twists we require that all
but at most one threshold exceed every fixed power of
$\log X$. Two exceptions can invalidate the formula.
We also give local inverse results for Gowers norms and
an existence criterion in several variables. The proof
uses a projection on the cofactor, independent sampling of
intermediate prime factors and simultaneous differencing
in the directions of the remaining forms.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.19em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{What can a weight on the cofactor change?}\label{sec:question}

Let $\alpha=e^{-1/2}$. Mark an integer $n\le X$ with a minus sign
if it has a prime factor exceeding $X^\alpha$, and with a plus sign
otherwise. Such a prime occurs at most once, so the mean sign is
\begin{equation}\label{eq:firstzero}
        \frac{\lfloor X\rfloor}X-
        2\sum_{X^\alpha<p\le X}\frac{\lfloor X/p\rfloor}X
             = 1-2\log(1/\alpha)+o(1)=o(1).
\end{equation}
This is the restriction of a completely multiplicative sign.
Its squared pretentious distance from one up to $X$ tends to one.
An observer of the prime factors above $X^\alpha$ can reverse
the sign on precisely the integers with a minus sign.
An observer of the factors above $X$ can do nothing.

Now give one observer the large factors of $n$ and another
those of $n+1$. Each chooses a weight independently of what
the other sees, according to rules agreed in advance. Multiply
the two weights and the given multiplicative functions.
Can the second observer help the first overcome
\eqref{eq:firstzero}? The example points to two questions.
Does a large correlation still force a relation between the
values at primes? Given the values at primes and prime powers,
when do suitable weights exist?

We address both questions for an arbitrary fixed number of
forms. Our results are conditional on the generalized Riemann
hypothesis for Dirichlet $L$-functions (GRH), except where
indicated. The one-variable results in Sections~\ref{sec:means}--\ref{sec:zeros}
and the elimination of unspecified factors in
Sections~\ref{sec:dilations}--\ref{sec:differences} require
no hypothesis on zeros. Section~\ref{sec:bands} gives an
unconditional construction of weights when the loss in
distance is concentrated on primes up to $X^{o(1)}$.

\subsection{Separate weights}

Write $\N=\{1,2,\ldots\}$, $\D=\{z\in\C:|z|\le1\}$ and
$\T=\{z\in\C:|z|=1\}$. A multiplicative function takes the
value one at one and respects products of coprime arguments.
We use natural logarithms. For $y\ge2$ put
\[
     S_y(m)=\prod_{p\le y}p^{v_p(m)},\qquad R_y(m)=m/S_y(m),
\]
where $p$ denotes a prime. We call $m$ smooth or rough at $y$
if $S_y(m)=m$ or $R_y(m)=m$, respectively. The integer one has
both properties. At a single site take
\begin{equation}\label{eq:reading}
  F(m)=f(S_y(m))\,h(R_y(m))\,B(R_y(m)),
\end{equation}
with $f\colon\N\to\D$ multiplicative, $h\colon\N\to[0,1]$
multiplicative and $B\colon\N\to\D$ arbitrary. The function
$h$ prescribes how much of the modulus on the large factors
must be kept. Our two main cases are
\begin{itemize}
\item $h=1$, so any weight on the cofactor is available,
\item $h=|f|$, which gives precisely the family
      $f(m)B'(R_y(m))$, $|B'|\le1$.
\end{itemize}
In the second case take $B'(d)=B(d)\ov{\ph(f(d))}$, where
$\ph(z)=z/|z|$ off zero and $\ph(0)=1$.

Fix $k\ge1$, integral forms and a period $M\ge1$ with
\begin{equation}\label{eq:forms}
  L_j(n)=a_j n+b_j,\qquad a_j>0,\qquad
  \beta_j=b_j/a_j\quad\text{pairwise distinct}\qquad(1\le j\le k).
\end{equation}
Set $J_X=[X,2X]\cap\Z$, $L=\log X$, $R=\log L$, and take
\[
      2\le y_j\le X,\qquad y_*=\min_j y_j\longrightarrow\infty .
\]
We always let $X\to\infty$. All functions in \eqref{eq:reading},
the thresholds and a disk-valued $M$-periodic weight $\psi$
may vary with $X$. We study
\begin{equation}\label{eq:product}
                A(n)=\psi(n)\prod_{j=1}^k F_j(L_j(n)).
\end{equation}
The rules $B_j$ can be chosen jointly, but each is evaluated
on just one cofactor. Nonpositive arguments are omitted.
For the forms in \eqref{eq:forms} these do not arise on $J_X$
once $X$ is large.

\subsection{The inverse question}

For a primitive Dirichlet character $\chi$ and real $t$ write
\[
 \cD(f,\chi n^{it};y)^2
     =\sum_{p\le y}\frac{1-\Re(f(p)\ov{\chi(p)}p^{-it})}p.
\]
The notation $\chi n^{it}$ means $m\mapsto\chi(m)m^{it}$.
Use the same distance between any two disk-valued functions,
with their values at $p$ in the two slots. For heights $t_j$ put
\begin{equation}\label{eq:moments}
      \bB(\bft)=\max_{0\le b<k}X^{-b}
                 \left|\sum_{j=1}^k t_j\beta_j^b\right| .
\end{equation}
These are the coefficients visible in the phase of
$\prod_j L_j(n)^{it_j}$ at scale $X$. For example at $n,n+1,n+2$
the heights $t,-2t,t$ give $\bB=2|t|/X^2$. Individually the
heights can be of order $X^2$ even when $\bB$ is small
\cite[Remark 1.9]{MRT}.

The $2^s$-th power of the Gowers norm $U^s(J)$ is the average
of $\prod_{\epsilon\in\{0,1\}^s}\conj^{|\epsilon|}
 A(n+\epsilon\cdot\mathbf d)$ over all integer cubes contained
in $J$, where $\conj$ denotes conjugation. At $s=1$ this
convention gives the modulus of the mean as the norm.

\begin{thm}[Global inverse theorem]\label{thm:inverse}
Suppose that on some interval $I\subset J_X$,
\begin{equation}\label{eq:big}
                         \left|\sum_{n\in I}A(n)\right|\ge\delta X
\end{equation}
for fixed $\delta>0$. There are primitive characters $\chi_j$
of bounded conductors and real heights $t_j$ such that
\begin{equation}\label{eq:global}
 \max_j\cD(f_j,\chi_j n^{it_j};y_j)^2+\bB(\bft)\ll1 .
\end{equation}
One can replace \eqref{eq:big} by $\|A\|_{U^s(J_X)}\ge\delta$
at any fixed positive order, or insert a polynomial nilsequence
of fixed bounded complexity in the sum in \eqref{eq:big}.
In all cases there is a progression of bounded step in $J_X$
on which $A$ has sum of modulus $\gg X$.
\end{thm}

A progression here means the intersection of an interval with
one residue class. The constants are uniform for $X,y_*$
sufficiently large, depending only on the forms, $M,\delta$
and the specified order or complexity. The nilsequences are
as in \cite[Theorem A.1]{Vhex}, with the convention described
in Section~\ref{sec:terminal}. The progression conclusion
is already \cite[Theorem 1.3]{M}. Vandermonde inversion gives
$|t_j|\ll X^{k-1}$ in \eqref{eq:global}. No growth relative
to $\log X$ is required of any $y_j$.

\subsection{Which weights can give a large sum?}

There are two further issues. At a fixed prime, the valuations
at the different forms must be compatible. On moving primes,
a one-variable mean like \eqref{eq:firstzero} may vanish.
We first describe how to measure the second effect.

At a single site, with a proposed pair $(\chi,t)$, put
\begin{align}
 z&=\min(y,L^{1/4}),\qquad v(m)=S_y(m)/S_z(m),\notag\\
 g(m)&=f(v(m))\ov{\chi(v(m))}\,v(m)^{-it},\notag\\
 \cA(f,h;\chi,t,y)
   &=\frac1X\sum_{\substack{d\le X\\ R_y(d)=d}}
           h(d)\left|\sum_{\substack{a\le X/d\\ S_y(a)=a}}g(a)\right|.
                                                        \label{eq:margin}
\end{align}
The dependence on $X$ is understood. We have set aside
the primes up to $z$ for a separate local calculation.
For $d$ fixed the remaining weight is constant on the inner
sum, so its phase can align that sum with the positive real
axis. Thus $\cA$ is an exact maximum in one variable.
It does not require an optimization over several forms.
Write $\cA_j$ for its value at site $j$.

\begin{thm}[Existence of weights]\label{thm:choice}
For $\psi=1$, the following are equivalent.
\begin{enumerate}
\item Along a subsequence there are weights $B_j$ for which
      $A$ has sum of modulus $\gg X$ on a progression of bounded
      step in $J_X$.
\item Along a subsequence some weights give
      $\|A\|_{U^s(J_X)}\gg1$ for a fixed $s\ge2$.
\item On one subsequence all of the following hold.
      For every fixed prime $p$ there is an integer $n_p$ with
      all $L_j(n_p)\ne0$ and
      \begin{equation}\label{eq:local}
          \liminf_X\prod_j
             |f_j(p^{v_p(L_j(n_p))})|>0.
      \end{equation}
      There are primitive characters of bounded conductors
      and real heights satisfying \eqref{eq:global} and
      \begin{equation}\label{eq:positive}
                             \min_j\cA_j\gg1 .
      \end{equation}
\end{enumerate}
One may use any fixed $s\ge2$ in the second assertion.
The weights in the first assertion can be taken to be
\begin{equation}\label{eq:twists}
               B_j(d)=\chi_j(d)d^{i(t_j+\theta_j/\log y_j)}
\end{equation}
with $\theta_j$ from a fixed finite set. The pairs in the third
assertion can be used here after passing to a further subsequence.
If at least two thresholds are at most $L^C$ for some fixed
$C$ along that subsequence, one can also obtain a large sum
on the whole of $J_X$, allowing a change of pairs.
\end{thm}

We extend this equivalence to several variables in
Corollary~\ref{cor:directions}. When the functions are fixed, \eqref{eq:local} simply requires
a point of simultaneous nonvanishing at each prime.
For varying functions its order of quantifiers matters.
Only finitely many primes need attention, since when $p>k$
and $p$ divides no slope we can avoid all roots modulo $p$.
Any finite list in \eqref{eq:twists} will be allowed to depend
on upper bounds for the distances and a positive lower bound
in \eqref{eq:positive}.

\begin{thm}[When the one-variable test is needed, unconditional]
\label{thm:margin}
At one site suppose $\cD(f,\chi n^{it};y)^2\le C_1$, with
$\chi$ of bounded conductor. No bound on $|t|$ is needed.
\begin{enumerate}
\item If $h=1$ and $y\le X^{1-\eta}$ with $\eta>0$ fixed,
      then $\cA\gg_{C_1,\eta}1$. If $\log y/\log X\to1$
      then for arbitrary $h$,
      \begin{equation}\label{eq:boundary}
          \cA=\left|X^{-1}\sum_{m\le X}g(m)\right|+o(1).
      \end{equation}
\item For every $h$, if $\log y=o(\log X)$, then
      \begin{equation}\label{eq:cost}
               \cA\gg1\quad\Longleftrightarrow\quad
                         \sum_{y<p\le X}\frac{1-h(p)}p=O(1).
      \end{equation}
      When this holds, $\theta=0$ suffices to witness the
      lower bound by the scalar in \eqref{eq:scalar} below.
\item For every fixed $u\ge1$ there are real completely
      multiplicative $f=f_X$, nonzero everywhere and signs
      on primes up to $y=X^{1/u}$, such that
      \[
             \sum_{p\le X}(1-f(p))/p=O_u(1),\qquad
                      \cA(f,|f|;1,0,y)=o(1).
      \]
      They can be taken to equal one eventually at each
      fixed prime.
\end{enumerate}
\end{thm}

Thus for $h_j=1$ the condition \eqref{eq:positive} in the
existence theorem is automatic away from the upper endpoint.
Keeping the whole multiplicative function can introduce
an obstruction at every fixed power of $X$. We give a prime
description of the obstruction in Section~\ref{sec:profiles}.
For fixed $f$ and $h=|f|$ the latter phenomenon disappears
below $X^{1-\eta}$, since a bounded distance up to $y\to\infty$
implies $\sum_p(1-|f(p)|)/p<\infty$.

For the opening example, take $f(p)=1$ up to $X^\alpha$
and $f(p)=-1$ above that point, and extend completely
multiplicatively. At $y=X$ the pair $(1,0)$ is admissible
and \eqref{eq:boundary} gives $\cA=o(1)$. We will see
in Theorem~\ref{thm:replace} that at this threshold the
scalar for this one pair controls the contribution of the
site in the presence of all the other weights. Even an observer
at $n+1$ cannot restore a large sum. The last assertion
requires a theorem on correlations. The one-variable calculation
alone would not rule out such help.

\section{Prescribed parameters and short intervals}\label{sec:windows}

The preceding inverse theorem finds some twists. We now ask
whether a given choice determines the correlation. Call a
threshold \emph{fast} if
\begin{equation}\label{eq:fast}
                           \frac{\log y}{\log\log X}\to\infty .
\end{equation}
We call it \emph{slow} if $y\le L^C$ for some fixed $C$.
In sequential arguments we can always arrange one of these
alternatives at every site by extraction. The inverse theorem
does not require such a classification in advance.

\subsection{A model with a scalar at each site}

Given a pair $(\chi,t)$ and a cutoff $2\le z\le y$ containing
all prime factors of the conductor, define
\begin{align}
   H_z(n)&=f(S_z(n))\,\chi(R_z(n))R_z(n)^{it},\qquad
            P_z(n)=H_z(n)n^{-it},                                    \label{eq:model}\\
   m_z&=\frac1X\sum_{n\le X} f(S_y(n)/S_z(n))h(R_y(n))B(R_y(n))
                          \ov{\chi(R_z(n))}R_z(n)^{-it}.               \label{eq:scalar}
\end{align}
For $z$ as in \eqref{eq:margin}, its maximum modulus over $B$
is exactly $\cA$. This follows by writing $n=ad$ with
$a=S_y(n)$ and $d=R_y(n)$, and absorbing the phase
$\ov{\chi(d)}d^{-it}$ into the weight. The model at this site is
$m_zH_z$. The cutoff in a formula for prescribed weights will
sometimes be smaller than the one in the definition of $\cA$.

We view $P_z$ as a function on the profinite integers
$\bZ=\prod_p\Z_p$, with Haar probability measure. For clarity
write $\chi=\prod_{p\mid q}\chi_p$ on units modulo the conductor
$q$, and extend to a completely multiplicative phase by
\begin{equation}\label{eq:theta}
                \Theta(n)=\prod_{p\mid q}
                         \chi_p(n/p^{v_p(n)}).
\end{equation}
Each $\chi_p$ acts on the local unit group. Then
$P_z(n)=\Theta(n)(f\ov\Theta\,n^{-it})(S_z(n))$.
The latter expression uses just the valuations up to $z$ and
the indicated units, and is defined almost everywhere.
When cutoffs are specified write
\begin{align}
  P(v)&=\psi(v)\prod_j P_{j,z_j}(L_j(v)),&
  \Phi(x)&=\sum_j t_j\log L_j(x),\notag\\
  m&=\prod_j m_{j,z_j},&
              A_0(n)&=mP(n)\exp(i\Phi(n)).                           \label{eq:joint}
\end{align}

\begin{thm}[Formula with prescribed parameters]\label{thm:formula}
Assume \eqref{eq:fast} at every site except possibly one
designated site $j_0$. Use $z_j=L^{1/4}$ at the fast sites
other than $j_0$ and, if designated, take
$z_{j_0}=\exp((\log y_{j_0})^{1/3})$.
For any choices of bounded conductors satisfying \eqref{eq:global},
\begin{align}
    \|A-A_0\|_{U^s(J_X)}&=o(1) \quad(s\ge1\text{ fixed}),\label{eq:globalmodel}\\
 \frac1X\sum_{n\in J\cap\Z}A(n)
    &=m\left(\frac1X\int_J\exp(i\Phi(x))\dd x\right)
                        \int_{\bZ}P(v)\dd v+o(1) .                   \label{eq:formula}
\end{align}
The second formula is uniform for intervals $J\subset[X,2X]$.
\end{thm}

With two slow sites even $f_j=h_j=1$ and the trivial
parameters can give a wrong answer in \eqref{eq:formula}.
We exhibit the obstruction in Section~\ref{sec:resonance}.
The maximum in \eqref{eq:margin} is used in
Theorem~\ref{thm:choice} only to decide existence. At a slow
site a positive maximum follows from the modulus condition
in \eqref{eq:cost} once the distances are bounded.

\subsection{The scale of the heights}

Fix $C_0>0$, an integer $H\to\infty$ with $H\le|J_X|$ and set
$Q=\max(1,X/H)$. For $x\in J_X$ let $\cJ_H(x)$ consist of
the integer intervals $J\subset J_X$ with $|J|\ge H$ and
$\operatorname{dist}(x,J)\le C_0|J|$. Write
\[
   \cN_{s,H}(A)=\frac1X\sum_{x\in J_X}\sup_{J\in\cJ_H(x)}
                                  \|A\|_{U^s(J)} .
\]
On a length $H$ interval the phase of a twist of height $t$
can lose its Taylor polynomial of degree $s-1$ in a cube of
order $s$. The first term one still sees is of order
$|t|(H/X)^s$. This accounts for the change from
\eqref{eq:global} to
\begin{equation}\label{eq:short}
       \max_j\cD(f_j,\chi_j n^{it_j};y_j)^2\ll1,\qquad
                                \bB(\bft)\ll Q^s .
\end{equation}

\begin{thm}[Short intervals]\label{thm:short}
Suppose $\cN_{s,H}(A)\ge\delta>0$ for a fixed $s\ge1$.
In each of the following ranges one obtains
\eqref{eq:short} with primitive characters of bounded conductors
and with \eqref{eq:positive}.
\begin{enumerate}
\item All thresholds are fast.
\item $Q$ is bounded.
\item $y_*\le(\log(2Q))^C$ for a fixed $C>0$.
\end{enumerate}
In particular, the assertion holds without any rate condition
on $y_*\to\infty$ when
\begin{equation}\label{eq:window}
                   H\le X\exp(-(\log X)^\eta)
                  \qquad(0<\eta<1\text{ fixed}).
\end{equation}
For general $H$ the assertion holds provided there are a primitive
$\chi$ of bounded conductor and $\tau\ll Q^s$ in absolute value
with
\begin{equation}\label{eq:productcondition}
                \cD\left(\prod_j f_j,\chi n^{i\tau};y_*\right)\ll1 .
\end{equation}

Conversely, suppose $s\ge2$ and $\psi=1$. For \emph{all} $H$
the conditions \eqref{eq:local}, \eqref{eq:short} with bounded
conductors and \eqref{eq:positive} on a common subsequence
suffice for weights of the form \eqref{eq:twists} to give
$\cN_{s,H}(A)\gg1$ on a further subsequence.
\end{thm}

Necessity of \eqref{eq:local} after extraction follows in all
cases from the mean absolute value. Multiplication of the
twists in \eqref{eq:short} implies \eqref{eq:productcondition}.
We leave open whether this last condition follows from
$\cN_{s,H}(A)\gg1$ in the remaining range, where $Q$ can tend
to infinity too slowly for \eqref{eq:window}. The constants in
the direct assertions may depend also on $s,C_0$, the fixed
bounds in the relevant case and $\eta$ in \eqref{eq:window}.
No constant depends on an unspecified rate of divergence.
For instance, uniformity in the first case means that $X,H$
and the smallest ratio in \eqref{eq:fast} need only be sufficiently
large in terms of the indicated data.

\begin{cor}[Profile at fast thresholds]\label{cor:profile}
If all thresholds are fast, take any pairs with bounded
conductors, bounded distances as in \eqref{eq:short} and
$|t_j|\le X^D$ for a fixed $D$. No bound on $\bB$ is needed.
Use $z_j=L^{1/4}$ throughout. Then
$\cN_{s,H}(A-A_0)=o(1)$ for every fixed $s\ge1$. For
$J^*=[\min J,\min J+|J|]$, $d_s=2^s$, one has
\begin{equation}\label{eq:profile}
 \frac1X\sum_{x\in J_X}\sup_{J\in\cJ_H(x)}
 \left|\|A\|_{U^s(J)}^{d_s}
       -|m|^{d_s}\|P\|_{U^s(\bZ)}^{d_s}
        \|\exp(i\Phi)\|_{U^s(J^*;\R)}^{d_s}\right|=o(1).
\end{equation}
Here the real norm uses Lebesgue measure normalized by cube
volume. On $\bZ$ the base and steps are independent Haar draws.
\end{cor}

The factorization into the continuous and profinite norms
is from \cite[Theorem 7.2]{E}. Our change is to the admissible
thresholds and to the resulting one-site models.

\section{Where the two questions meet}\label{sec:strategy}

\subsection{From prime information to a model}

Take a fast threshold $y$. Suppose first that $f=\omega$ is
a completely multiplicative phase. Put
\[
    Y=\min(y,\exp(R^2)),\qquad U=\log Y,\qquad K=U/R,\qquad z=L^{1/4}.
\]
Then $K\to\infty$, possibly very slowly. Move the values on
$Y<p\le y$ and the whole penalty into the weight to write
\[
                       F(n)=\omega(S_Y(n))\,B_0(R_Y(n)).
\]
One might try to find a single large Mellin coefficient of
$F$ and subtract the corresponding twist. Two difficulties
arise. First, a power saving in $\log X$ for the remaining
twisted means is needed to use the argument of
\cite[Section 10]{E}. The reciprocal mass between $z$ and
$Y$ is only $\log(4K)+o(1)$. Second, the factors at small
primes can make the mean vanish even if the weight on the
cofactor is a perfect twist.

Instead we approximate $B_0$ on each logarithmic interval
of width $U$. On such an interval we keep the large coefficients
against characters and frequencies $2\pi k/U$.
This creates a sum of many terms. The subtracted sequence
has small twisted means with a power saving and retains the
dilation rule up to $Y$. It can grow with $X$. We verify
the second moment estimates needed to use the local argument
of \cite{E} for this sequence.

Here is how the many terms can yield a single scalar.
If a prime $p$ between $z$ and $Y$ divides $n$, a mode with
parameters $\chi,t$ acquires a factor
$\omega(p)\ov{\chi(p)}p^{-it}$ relative to that twist.
Replacing the powers of $p$ by independent geometric draws
therefore introduces the product
\begin{equation}\label{eq:preview}
                 \prod_{z<p\le Y}
        \frac{1-1/p}{1-\omega(p)\ov{\chi(p)}p^{-it}/p}.
\end{equation}
Its modulus is small outside a narrow range of frequencies.
That fact by itself would not justify summation over all modes.
We first mark one prime in $Y^\eta<p\le Y$. A Bessel estimate
on this prime set controls the sum of absolute amplitudes
\emph{before} using \eqref{eq:preview}. To justify the
independent draws we retain the phases of all modes at once
in a comparison on fixed blocks. These two arguments occupy
Sections~\ref{sec:sampling} and~\ref{sec:selection}.

\subsection{What a slow site can hide}

After replacement at fast sites there can still be several
unknown factors. To see the issue, leave the factors at $n$
and $n+1$ unspecified and take explicit twists of heights
$t,t'$ at $n+2,n+3$. If a large sum forces four simultaneous
heights, multiplying the test polynomials $1,T$ by
$T(T-1)$ gives
\[
                    2t+6t'=O(X^2),\qquad 4t+18t'=O(X^3).
\]
The converse linear algebra is easy. We can assign the first
two heights to cancel the two lowest moments, and then use
these bounds for the other two. The problem is to prove the
displayed restrictions with no frequencies given at the first
two sites.

We dilate all arguments by the same prime $p$. After freeing
the residue of the base, the shifted arguments involve
$v+pj$ for $j=0,1,2,3$. A translation of $(p,v)$ by $(1,0)$
fixes the first argument and a translation by $(1,-1)$ fixes
the second. Two applications of Cauchy--Schwarz thus remove
both unknowns. In the remaining phase the coefficients of
certain monomials in the two steps and $p$ are precisely
the two expressions above, up to nonzero constants.
For local norms the same translations remove the unknowns
simultaneously at every vertex. We must free the residue of
each cube step as well as the base. This gives the extra power
$(X/H)^s$ in the height bounds.

A different issue remains. The heights assigned by linear
algebra need not fit the values at primes. At the slow sites
we can move them by $O(\sqrt X)$ with sum zero and use a
resonance argument to fit all but one function.
Fitting the last requires information on the \emph{product}
up to the smallest threshold. In the global problem this is
exactly the input \cite[Theorem 1.1]{M}. The proof uses
the values at the actual primes for this $X$. Testing only
limits at fixed primes would miss a possible obstruction.

\subsection{Relation with earlier work}

For the product obstruction at logarithmic weights and for
ordinary correlations at almost all scales, see Tao and
Ter\"av\"ainen \cite[Theorem 1.2 and Corollary 1.6]{TTlog}
and \cite[Theorem 1.7 and Corollary 1.8]{TT}.
Individual nonpretentiousness conditions appear in
Klurman, Mangerel and Ter\"av\"ainen
\cite[Theorems 1.2 and 1.7]{KMT}.
For ordinary binary correlations see the theorem of OpenAI
\cite[Theorem 1.2]{OAI7} and the quantitative results
\cite[Theorem 1.1]{Anon} and \cite[Theorem 1.1]{ZL}.
Quantitative results for two M\"obius factors or a factor
taking the value $-1$ on large primes are given by Lichtman
\cite[Theorem 1.1]{Lichtman} and Hughes
\cite[Theorems 1 and 2]{Hughes}. For polynomial and nilsequence
twists see Wu and Peng \cite[Theorem 1]{WPPoly} and
\cite[Theorem A and Corollary 1.1]{WPNil}. Their moving
nilsequence result \cite[Theorem 1]{WPMove} concerns products
of fixed functions on long logarithmic ranges of scales.
These results retain multiplicativity at large primes. Even at one site
\eqref{eq:reading} can have arbitrarily specified unrelated
values on different products of large primes.

The principal input on ordinary Chowla correlations is
Vojdanovski's work \cite{Vhex}, especially the recovery of
exterior conditional means and the transfer of local
correlations to larger lengths. A related special case in
the Lean development \cite{Kel}, theorem
\texttt{rough\_three}, concerns three Liouville signs at
$n-a,n,n+b$ with separate bounded real weights on the
three rough parts. We use the analytic arguments of
\cite{Vhex} through the versions in \cite{E,P,Erase,B,M}.
The box of characters and heights, and the place where
the phase may vary, matter for these applications.

The ordinary joint law of the largest prime factors at
$n,n+1$ is the subject of \cite[Theorem 1.1]{OAI12}.
That law concerns two particular readings. An arbitrary
weight on one rough part, with a Liouville factor and a
multiplicative modification at the other site, occurs in
\cite[Theorem 3.3]{Pouly}, with a power saving in $\log X$
at $y=\exp(L^{0.9})$. Our estimates here are qualitative.

For \eqref{eq:reading} with $h=1$,
\cite[Theorems 1.1 and 8.1]{E} gives the simultaneous
inverse theorem and a formula when all but at most one
threshold are at least $\exp(L^\alpha)$ for fixed
$\alpha>0$. The local profile in \cite[Theorem 7.2]{E}
assumes this lower bound at all sites.
For fixed multiplicative functions and polylogarithmic
thresholds the product criterion of \cite[Theorem 1.2]{P}
already answers the global existence question.
For varying functions at those thresholds see
\cite[Theorem 1.2]{M}. We need both types of result in
the mixed problem. Simply replacing a fast threshold by a
power of $L$ would discard most of the primes in its distance.

For a single multiplicative function, local inverse results
at power scales and the Taylor obstruction are developed by
Matom\"aki, Radziwi\l\l\ and Tao \cite[Theorem 1.4]{MRTF}
and Matom\"aki, Radziwi\l\l, Tao, Ter\"av\"ainen and Ziegler
\cite[Theorems 1.3 and 1.5]{MRTTZ}.
For local Fourier estimates see also
\cite[Theorem 1.1]{Walsh} and \cite[Theorem 1.3]{Pilatte}.
The new feature in the local height argument here is
the elimination of several unspecified factors while
retaining the differences at the scale of the window.

All uses of GRH in the new estimates are through
bounds for primes at polynomial heights or through the
results just specified in \cite{E}. We keep GRH explicit
so that the dependence on recent work on zeros can be
assessed separately. We do not deduce the analytic
extensions in this article from formal verification of
an unweighted Chowla theorem.

\section{Optimizing a weight in one variable}\label{sec:means}

For the next three sections we work unconditionally.
In \eqref{eq:margin} the sum for a fixed $d$ ends at $X/d$.
It is natural to record this endpoint in units of $\log y$.
In this section let $g$ be \emph{any} disk-valued multiplicative
function with
\begin{equation}\label{eq:smallcost}
                \sum_{p\le y}(1-\Re g(p))/p\le C_1
\end{equation}
and let $0\le h\le1$ be arbitrary. Put
\begin{align}
   U_y&=\frac{\log X}{\log y},\qquad s_d=\frac{\log(X/d)}{\log y},
           & M_y(s)&=y^{-s}\sum_{\substack{a\le y^s\\S_y(a)=a}}g(a),
                                                                  \label{eq:smoothmean}\\
   \cM(B)&=\frac1X\sum_{n\le X}g(S_y(n))h(R_y(n))B(R_y(n)),&
   \cA&=\sum_{\substack{d\le X\\R_y(d)=d}}\frac{h(d)}d|M_y(s_d)|.
                                                                  \label{eq:max}
\end{align}
Then $\sup_{|B|\le1}|\cM(B)|=\cA$. For $g$ in \eqref{eq:margin}
and $B(d)=d^{i\theta/\log y}$ this $\cM(B)$ equals
\eqref{eq:scalar} with the weight \eqref{eq:twists}.

\subsection{Averaging out one prime}

The following argument needs the small real loss in
\eqref{eq:smallcost}. The sum of $|1-g(p)|/p$ can be
unbounded. Compare the variation estimate of Granville
and Soundararajan \cite[Proposition 4.1]{Spectrum}.

\begin{lem}\label{lem:equi}
Let $Y\to\infty$ and $G\colon\N\to\D$ be multiplicative
with $\sum_{p\le Y^a}(1-\Re G(p))/p\le C_1$ for fixed $a>0$.
On every compact interval $[c,D]\subset(0,\infty)$ the functions
$M(s)=Y^{-s}\sum_{m\le Y^s}G(m)$ satisfy
\[
     \lim_{\lambda\downarrow0}\limsup_{Y\to\infty}
       \sup_{|s-s'|\le\lambda}|M(s)-M(s')|=0 ,
\]
uniformly over $G$, with both arguments in the interval.
In particular the assertion holds for $M_y$ in
\eqref{eq:smoothmean}.
\end{lem}

\begin{proof}
Fix $0<\alpha<\beta<\min(a,c/4)$ and write
$V=\sum_{Y^\alpha<p\le Y^\beta}1/p=\log(\beta/\alpha)+o(1)$.
In this proof the prime sums run over that band.
With $x=Y^s$ the mean of $(\sum_{p\mid m}1-V)^2$ for
$m\le x$ is at most $V+o(1)$, by counting multiples and
pairs of multiples. The rounding error is
$O((1+V)^2Y^{2\beta}/x)$. Insert the count divided by $V$
in $M(s)$ and take out $p$. Multiples of $p^2$ cost at
most $2V^{-1}\sum_p p^{-2}$. Hence
\[
            M(s)=\frac1V\sum_p\frac{G(p)}p M(s-\log_Y p)
                          +O(V^{-1/2})+o(1).
\]
The error from setting $G(p)=1$ here is at most
$(2C_1/V)^{1/2}$, since $|1-G(p)|^2\le2(1-\Re G(p))$.

On every dyadic interval in $t$ within the band,
$M(s-\log_Y t)$ has bounded variation with an absolute
bound. In fact $x/t$ varies by a factor of at most two,
and the variation of the unnormalized sum is at most
the number of integers in this range. Thus the prime
number theorem with classical error and partial summation
with $1/t$ give
\begin{equation}\label{eq:avmark}
 M(s)=\frac1{\log(\beta/\alpha)}
         \int_\alpha^\beta M(s-u)\frac{\dd u}u
             +O_{C_1}(V^{-1/2})+o_{\alpha,\beta,c,D}(1).
\end{equation}
Indeed the error per dyadic interval before division by $V$
is $O(\exp(-c'\sqrt{\alpha\log Y}))$ for some $c'>0$,
and there are $O(\log Y)$ intervals.

The kernel on the right has $L^1$ translation error
$O_{\alpha,\beta}(\lambda)$ at distance at most $\lambda$.
Fix $\beta$, take $\alpha$ sufficiently small, then take
$\lambda$ sufficiently small. This proves the assertion.
For $M_y$ take $G(m)=g(m)\ind_{S_y(m)=m}$ and $a=1$.
\end{proof}

\begin{prop}[A finite choice of weights]\label{prop:finite}
For $C_1,\eps>0$ there are a period $T>0$ and a finite
list of trigonometric polynomials of period $T$, of modulus
at most one on $\R$, with the following property for
$y$ sufficiently large. For each $g,X,y$ one polynomial
$P$ on the list satisfies
\begin{equation}\label{eq:finite}
               \Re\cM(d\mapsto P(s_d))\ge\cA-\eps
\end{equation}
simultaneously for every $h$. Thus if $\cA\ge2\eps$,
then for some $\theta$ in a fixed finite set,
\[
          |\cM(d\mapsto d^{i\theta/\log y})|\gg_{C_1,\eps}1 .
\]
\end{prop}

\begin{proof}
We first bound the mass near the two ends of the $s$-range.
The standard upper sieve bound for the count of rough
integers up to $v\ge y$ is $O(v/\log y)$, as used in
\cite[Section 3.2]{E}. Below $y$ there is just the integer one.
Summing over dyadic intervals gives, for the $d$ of
\eqref{eq:max}, $0<c<1/2$ and $D\ge2$,
\begin{equation}\label{eq:ends}
    \sum_{s_d<c}\frac1d\ll c+\frac1{\log y},\qquad
    \sum_{s_d\le D}\frac1d\ll 1+D,\qquad
    \sum_{s_d>D}\frac{|M_y(s_d)|}d\ll\frac1D .
\end{equation}
For the first estimate $d>X/y^c>1$. For the last one
majorize the sum by the proportion of $n\le X$ with
$s_{R_y(n)}>D$. Use
\[
           s_{R_y(n)}=\frac{\log(X/n)+\log S_y(n)}{\log y}.
\]
The two terms in the numerator have means $O(1)$ and
$O(\log y)$ respectively, the second by counting multiples
of prime powers.

Choose $c$ small and $D$ large to make twice the end
cost less than $\eps/3$ for all large $y$.
On $[c,D]$ apply the continuous map
$w\mapsto\ov w/\max(\eta,|w|)$ to the normalized sum, obtaining
\[
                      \frac{\ov{M_y(s)}}{\max(\eta,|M_y(s)|)} .
\]
Its product with $M_y(s)$ differs from $|M_y(s)|$ by at most
$\eta$. Choose $\eta$ to lose less than $\eps/3$ by
\eqref{eq:ends}. For any fixed accuracy, Lemma~\ref{lem:equi}
gives a finite set of continuous disk-valued approximants
on $[c,D]$ for all large $y$. Take a fine fixed grid,
round the values on the grid and interpolate linearly.
Extend linearly to zero at both ends of $[0,T]$ with
$T=D+1$. The Fej\'er means of the periodic extensions
are bounded by one. A fixed degree suffices for all of
them by uniform convergence. Taking the total approximation
error small enough to lose less than $\eps/3$ proves
\eqref{eq:finite}. If the largest degree is $N$, the
sum of absolute coefficients is at most $2N+1$ and
$s_d=U_y-\log_y d$. This gives the last claim with
$\theta=2\pi j/T$, $|j|\le N$.
\end{proof}

\subsection{Removing primes below a subpower of the length}

For a multiplicative $F$ with values in $\D$ write
\[
        E_y(F)=\prod_{p\le y}\left((1-1/p)
                           \sum_{r\ge0}\frac{F(p^r)}{p^r}\right).
\]
The separation of small prime factors is classical.
See in particular \cite[Propositions 4.4 and 4.5]{Spectrum}.
For our hypotheses the following short compactness argument
will be useful.

\begin{lem}\label{lem:small}
Suppose $\sum_{p\le X^a}(1-\Re F(p))/p\le C_1$ for a fixed
$a>0$. If $2\le y=X^{o(1)}$, then
\begin{equation}\label{eq:small}
   \frac1X\sum_{n\le X}F(n)
       =E_y(F)\frac1X\sum_{n\le X}F(R_y(n))+o(1) .
\end{equation}
No lower bound on individual Euler factors is required.
\end{lem}

\begin{proof}
For $G=F,F\circ R_y$ take the profiles of Lemma~\ref{lem:equi}
with $Y=X$. Along any sequence one can extract convergence
of both, uniform on compact subintervals of $(0,\infty)$, to
bounded continuous functions. Extract first on rational
arguments and then use the lemma. Also extract a limit of
$E_y(F)$, whose modulus is at most one.

For $b>0$ and $\sigma=1+b/\log X$ one has
\begin{equation}\label{eq:laplace}
  \int_0^\infty e^{-bs} X^{-s}\sum_{n\le X^s}G(n)\dd s
         =\frac1{\sigma\log X}\sum_{n\ge1}G(n)n^{-\sigma},
\end{equation}
by absolute convergence. The transform for $F$ is the
transform for $F\circ R_y$ multiplied by the product
defining $E_y(F)$ with each $1/p$ changed to $p^{-\sigma}$,
including in the powers. Each factor still has modulus at
most one, and its derivative in $\sigma\ge1$ is
$O((\log p)/p)$. Thus the multiplier differs from $E_y(F)$
by $O_b(\log y/\log X)=o(1)$.

Pass to the limit by domination. Equality of Laplace
transforms gives equality of the two limiting functions
after multiplying the second by the limiting Euler product.
Indeed integer $b\ge1$ suffice, by polynomial approximation
on $[0,1]$ after $v=e^{-s}$ and continuity on $(0,1)$.
Evaluating at $s=1$ gives \eqref{eq:small}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:margin}(2)]
Put $H_1=h\circ R_y$. Its mean up to $X$ majorizes $\cA$.
For a nonnegative multiplicative function $H_1\le1$ this mean
is bounded below by a positive constant if and only if
$\sum_{p\le X}(1-H_1(p))/p=O(1)$. For necessity one can count
the primes dividing an integer exactly once as in
\eqref{eq:loss} below. For sufficiency apply Hildebrand
\cite[Theorem 2, p.~211]{Hild} with $K=K_1=K_2=1$, $z=2$.
His product $R(H_1,X)$ has logarithm
$-\sum_{p\le X}(1-H_1(p))/p+O(1)$ and his factor
$\sigma_-(u)=u\rho(u)$ stays positive on compact subsets
of $[1,\infty)$, where $\rho$ is the Dickman function.
Both error terms tend to zero.

Under the right hand condition in \eqref{eq:cost}, apply
Lemma~\ref{lem:small} to $F=gH_1$, with $g$ as in
\eqref{eq:margin}. The hypothesis holds with $a=1$,
$F\circ R_y=H_1$, and
\[
                 \log|E_y(F)|
                    =-\sum_{z<p\le y}\frac{1-\Re g(p)}p+O(1/z).
\]
Indeed the factors up to $z$ are one and for $p>z$ we
can expand the logarithm with error $O(1/p^2)$.
The mean of $F$ is therefore bounded away from zero in
modulus. This is exactly $\cM(1)$.
\end{proof}

\section{The scalar at a fixed power of the length}\label{sec:profiles}

Here the cofactor can have only a bounded number of prime
factors. We will describe their total contribution by a measure.
The point mass at zero in that measure represents the cofactor
one. Dropping it would lose the obstruction in
\eqref{eq:firstzero} altogether.

Return to \eqref{eq:smoothmean}--\eqref{eq:max}. Assume
$U_y\to u<\infty$ and $g(p^r)=1$ for all $p\le z$ and
$r\ge1$, where $z\to\infty$. Assume $h$ is multiplicative
and keep \eqref{eq:smallcost}. Along a subsequence one has,
with $v_p=\log p/\log y$ in this section only,
\begin{align}
    \sum_{p\le y}\frac{g(p)}p\delta_{v_p}
                  &\longrightarrow \phi(v)\frac{\dd v}v
                            &&(0<v\le1),\notag\\
    \sum_{y<p\le X}\frac{h(p)}p\delta_{v_p}
                  &\longrightarrow \mu(\dd v)
                =\ind_{[1,u]}(v)w(v)\frac{\dd v}v .                   \label{eq:primeprofiles}
\end{align}
The first limit is against compactly supported continuous
functions on $(0,1]$, the second weakly on a common compact
interval. Existence after extraction, $|\phi|\le1$,
$0\le w\le1$ and absence of atoms at positive endpoints
follow from Mertens' theorem. In particular when $u=1$
the second measure is zero. Also
$\int_0^1(1-\Re\phi(v))\dd v/v\le C_1$.

\begin{prop}\label{prop:profile}
On any subsequence giving \eqref{eq:primeprofiles}, let $E=E_y(g)$.
There is a unique bounded continuous $D_\phi$ on $(0,\infty)$ with
\begin{equation}\label{eq:laplacephi}
 \int_0^\infty e^{-bs}D_\phi(s)\dd s
      =\exp\left(\gamma+\int_0^1\phi(v)(e^{-bv}-1)\frac{\dd v}v\right)
                                 \qquad(b>0),
\end{equation}
where $\gamma$ is Euler's constant. One has $|E|\gg_{C_1}1$ and
$M_y(s)/E\to D_\phi(s)$ uniformly on every compact subinterval
of $(0,\infty)$. Put
\[
                \nu=\sum_{j\ge0}\frac{\mu^{*j}}{j!},
                  \qquad \mu^{*0}=\delta_0.
\]
Then for each fixed real $\theta$,
\begin{align}
    \frac{\cA}{|E|}&\ \longrightarrow\
                 \int_{[0,u)}|D_\phi(u-v)|\,\nu(\dd v),              \label{eq:profilemax}\\
    \frac{\cM(d\mapsto d^{i\theta/\log y})}{E}
           &\ \longrightarrow\
              \int_{[0,u)}D_\phi(u-v)e^{i\theta v}\,\nu(\dd v).
                                                                         \label{eq:profilephase}
\end{align}
\end{prop}

\begin{proof}
We have $\log|E|=-\sum_{p\le y}(1-\Re g(p))/p+O(1/z)$.
Apply Lemma~\ref{lem:equi} to obtain compactness as in
Lemma~\ref{lem:small}. In \eqref{eq:laplace} take $X=y$
and $G(m)=g(m)\ind_{S_y(m)=m}$. Division by $E$ gives
\[
 \frac1{\sigma\log y}\prod_{p\le y}(1-1/p)^{-1}
       \prod_{p\le y}
        \frac{\sum_{r\ge0}g(p^r)p^{-r\sigma}}
             {\sum_{r\ge0}g(p^r)p^{-r}},\qquad \sigma=1+b/\log y .
\]
The first product with the prefactor tends to $e^\gamma$.
The logarithm of the second product, continued along the
real segment from one, is
\[
               \sum_{p\le y}\frac{g(p)}p(e^{-bv_p}-1)+o(1).
\]
Indeed the error at each prime is $O(1/p^2)$ and tends
to zero at fixed primes, where the local series are
eventually geometric. All denominators are nonzero for
large $y$. The contribution from primes up to $y^\eta$
to the displayed sum is $O_b(\eta)$ by summing
$(\log p)/p$. This proves \eqref{eq:laplacephi} on every
further subsequence where the profiles converge. Uniqueness,
as in the proof of Lemma~\ref{lem:small}, gives the asserted
convergence without a further restriction.

The measures on $\log_y d$ with mass $h(d)/d$ at rough
$d\le X$ converge to $\nu$ restricted to $[0,u]$.
Indeed the number of prime factors is at most $\lfloor U_y\rfloor$.
Repeated primes in $d$ or repeated entries of a tuple cost
$O_u(\sum_{p>y}p^{-2})$ by the bounded reciprocal mass of
the entire range. Ordered tuples of distinct primes give
the corresponding convolution divided by the factorial,
with the sum of the arguments restricted to $[0,U_y]$.
The moving endpoint is allowed since $\nu$ has no atom
at $u>0$. In the sums for \eqref{eq:profilemax} and
\eqref{eq:profilephase}, discard $s_d<\eta$ at cost
$O_{C_1}(\eta)+o(1)$ by \eqref{eq:ends}. Use uniform
convergence on the remaining compact interval and send
$\eta$ to zero.
\end{proof}

Differentiating \eqref{eq:laplacephi} and using uniqueness
gives the integral equation
\begin{equation}\label{eq:dick}
          sD_\phi(s)=\int_0^{\min(1,s)}\phi(t)D_\phi(s-t)\dd t .
\end{equation}
Both sides are continuous for $s>0$, by continuity of
translation of the integrable kernel. This is the type of
equation used in the theory of mean values of multiplicative
functions, see \cite[(1.5), Proposition 1 and Section 4]{Spectrum}.
Here $\phi$ need not be one on any initial interval.
The normalization by $E$ retains the phase contributed by
primes with $\log_y p$ tending to zero.

For $\phi=1$ we have $D_1=\rho$, the Dickman function.
Indeed take $g=1$ in the proof to see that $D_1=1$ on
$(0,1]$. Equation \eqref{eq:dick} then gives
$s\rho'(s)=-\rho(s-1)$ for $s>1$. Positivity follows
from the integral equation by considering a first zero,
and the derivative gives monotonicity. Moreover
\[
       \left|\int_0^\infty e^{-bs}D_\phi(s)\dd s\right|
                        \ge\int_0^\infty e^{-bs}\rho(s)\dd s
                        \ge\frac{1-e^{-b}}b ,
\]
since $\Re\phi\le1$ in \eqref{eq:laplacephi}.
Taking $b\to\infty$ shows that $D_\phi$ cannot vanish
identically on any $(0,\eta)$.

\begin{proof}[Proof of Theorem~\ref{thm:margin}(1)]
If $h=1$ and $u>1$ is finite, the term $\mu$ in
\eqref{eq:profilemax} has positive density almost everywhere
just to the left of $u$. The preceding nonvanishing makes
the limit strictly positive. The same argument applies to
any $h$ with this positivity property. For the uniform bound
with $h=1$, any sequence of failures has an extraction with
$U_y\to u\in[1/(1-\eta),\infty]$. Finite $u$ was just treated,
and $u=\infty$ follows from Theorem~\ref{thm:margin}(2).
Finally if $U_y\to1$, the proportion of $n\le X$ with
$R_y(n)>1$ is at most $\sum_{y<p\le X}1/p=o(1)$. Keeping
only the cofactor one gives \eqref{eq:boundary}, even
without the distance bound.
\end{proof}

\section{Zeros at the endpoint and in the interior}\label{sec:zeros}

\subsection{One fixed function}

One can realize the obstruction \eqref{eq:firstzero} infinitely
often with a \emph{fixed} completely multiplicative phase.
Take $f,\ov f$ at $n,n+1$. Assume that $f$ has been specified
on the primes up to $X_{j-1}$. Choose $T_j>0$ so that
\[
             \sum_{p\le X_{j-1}}\frac{|f(p)-p^{iT_j}|^2}p<1/j .
\]
This is possible by Kronecker's theorem, since the logarithms
of distinct primes are linearly independent over $\Q$.
Then choose $X=X_j$ so large that $X_{j-1}<L^{1/4}$,
$L<X^\alpha$ and $T_j<\sqrt X$. On the new primes up to $X$
take $f(p)=p^{iT_j}$ for $p\le X^\alpha$ and $f(p)=-p^{iT_j}$
above $X^\alpha$. Take $y_1=X$, $y_2=L$ and $h_1=h_2=1$.
The two heights $T_j,-T_j$ with trivial characters satisfy
\eqref{eq:global}, and \eqref{eq:local} holds at every prime.
In the first scalar the old primes have been set aside,
so \eqref{eq:firstzero} gives $\cA_1=o(1)$ for these pairs.

This calculation does not exclude other choices of heights.
It is the replacement at the \emph{given} first height in
Theorem~\ref{thm:replace} below that forces every choice of
weights to give small correlations on these scales, under
GRH. It also allows additional factors on distinct forms.
The functions themselves have no zeros at prime powers.

\subsection{A zero at any fixed power when the modulus is kept}

\begin{proof}[Proof of Theorem~\ref{thm:margin}(3)]
Fix $u\ge1$. We will concentrate the contribution to the
smooth mean on integers having an odd number of prime
factors in one short range. This permits a sign change in
the mean. Choose an odd integer $m>u$ and real numbers
\[
                \frac{u}{m+1}<a<b<\frac{u}{m}.
\]
For $0<r<a$ and $-1\le\lambda\le0$ let $\phi$ equal one
on $(0,r]$, $\lambda$ on $[a,b]$ and zero elsewhere in
$(0,1]$. Then
\begin{align}
  D_\phi(u)&=\frac{\exp(-\lambda\log(b/a))}{r}
                          \sum_{j=0}^m\lambda^j c_j(r),\notag\\
  c_j(r)&=\frac1{j!}\int_{[a,b]^j}
                \rho\left(\frac{u-\sum_i t_i}{r}\right)
                                    \prod_i\frac{\dd t_i}{t_i}.
                                                                  \label{eq:polynomial}
\end{align}
Here $c_0(r)=\rho(u/r)$. To verify the formula, the part up
to $r$ together with $e^\gamma$ in \eqref{eq:laplacephi}
gives the transform of $r^{-1}\rho(s/r)$. The band $[a,b]$
contributes the constant $\exp(-\lambda\log(b/a))$ and
the exponential of the transform of
$\lambda\ind_{[a,b]}(t)\dd t/t$. Expand this last exponential
in convolution powers. Their supports begin at $ja$, so
the series is locally finite. The resulting continuous
function on $(0,\infty)$ is bounded by the total variation
estimate from the exponential series. At $u$ all terms of
orders up to $m$ have the full domain in \eqref{eq:polynomial}
and all higher orders vanish.

By monotonicity of $\rho$, for $0\le j<m$ we have
\begin{align*}
      c_j(r)&\le\frac{\log(b/a)^j}{j!}\rho((u-jb)/r),\\
      c_m(r)&\ge\frac{\log(b/a)^m}{m!}\rho((u-ma)/r).
\end{align*}
Here $ma>mu/(m+1)>(m-1)u/m>(m-1)b$.
Since $s\rho(s)\le\rho(s-1)$ for $s>1$ by \eqref{eq:dick},
we have $c_j(r)/c_m(r)\to0$ as $r\downarrow0$.
Fix $r$ so small that $c_m(r)>\sum_{j<m}c_j(r)$.
The polynomial is negative at $-1$ and positive at zero.
Take a root $\lambda\in(-1,0)$.

Put $y=X^{1/u}$ and $f(p)=1$ up to $y^r$.
On the three remaining bands up to $y$, in increasing order,
choose signs with means $0,\lambda,0$ and bounded discrepancy
in the unweighted prefix counts on each band.
For desired mean $\xi$ use $\lfloor l(1+\xi)/2\rfloor$
positive signs among the first $l$ primes of the band.
By partial summation the discrepancy of the reciprocal
sum on any subinterval is $O(y^{-r})$.
Set $f(p)=1/\log y$ above $y$ and extend by complete
multiplicativity. Thus for the trivial pair and $h=|f|$
the first limit in \eqref{eq:primeprofiles} is the desired
one, since $y^r>L^{1/4}$ eventually. The second measure
is zero. Also $\sum_{p\le X}(1-f(p))/p\le2\log(u/r)+o(1)$.
Formula \eqref{eq:profilemax} now gives $\cA=o(1)$.
\end{proof}

There is a direct interpretation on intervals, still without
GRH. In the last construction the mean of $|f|$ up to $X$
is at least $\rho(u)+o(1)$. Yet every sum of
$f(n)B(R_y(n))$ over an interval in $[X,2X]$, even restricted
to a fixed residue class, is $o(X)$ uniformly in $B$.
Indeed the terms with $R_y(n)>1$ cost $O(X/\log y)$.
For the others, the smooth means up to $cX$, $1\le c\le2$,
tend uniformly to zero by Proposition~\ref{prop:profile}.
For a class restriction write $F(n)=f(n)\ind_{S_y(n)=n}=1*H_1$
by Dirichlet convolution, so
$H_1(p^j)=F(p^j)-F(p^{j-1})$. The support of $H_1$ consists
of integers rough at $y^r$. Up to $2X$ these have boundedly
many prime factors, so $|H_1|\ll_u1$ there and
$\sum_{d\le2X}|H_1(d)|=o(X)$ by the upper sieve bound.
Each such $d$ is coprime to the fixed modulus eventually.
Counting multiples in the class therefore gives the result.

\section{The target for a single fast site}\label{sec:separation}

We turn to the analytic part of the proof. The object we will
subtract is bounded. Between the original and final functions
we use an auxiliary projection which need only be controlled
in mean square.

\subsection{Two estimates for oscillation}

We record the prime estimate used under GRH. For any fixed
$D\ge1$, $2\le A\le X^2$, any interval $J\subset[A,2A]$,
$|t|\le X^D$ and $\chi$ modulo $q\le X^D$,
\begin{equation}\label{eq:pnt}
    \sum_{p\in J}\chi(p)p^{it}
       =\ind_{\chi\ \mathrm{principal}}\int_J\frac{v^{it}}{\log v}\dd v
                           +O_D(A^{1/2}L^4).
\end{equation}
See \cite[Section A.20]{Vhex} and \cite[Lemma 3.1]{E}.
This includes imprimitive characters. The height bound here
is in terms of $X$ even when $A$ is only a power of $L$.
All subsequent applications to reciprocal weights use partial
summation on dyadic intervals, giving total error
$O_D(L^4 A_0^{-1/2})$ from $A_0$ upwards.

For integers we use the following unconditional calculation.
We give a form that also applies when we take differences
in the cube steps later in the proof.

\begin{lem}\label{lem:osc}
Let $\alpha_1,\ldots,\alpha_b$ be distinct fixed real
numbers and $|t_i|\le X^D$. For $Z=X^{1+o(1)}$ put
\[
      f(n)=\sum_{i=1}^b t_i\log(n+\alpha_i),\qquad
      c_j=Z^{-j}\sum_i t_i\alpha_i^j,\qquad
      B_*=\max_{0\le j<b}|c_j|.
\]
Work in a fixed compact subinterval of $0<n/Z<\infty$.
If $B_*\le X^{1/4}$, the variation of $\exp(if)$ is
$O(X^{1/4})$. If $B_*>X^{1/4}$, the sum of $\exp(if)$
over any subinterval and class of modulus $q\le X^{1/10}$
is $O(X^{1-c})$ for some $c>0$ depending only on the
fixed data. When $B_*\to\infty$, both the integral and
the sums in fixed classes are $o(Z)$, uniformly on
subintervals.
\end{lem}

\begin{proof}
By Vandermonde inversion $\max_i |t_i|\ll B_* Z^{b-1}$.
Up to an additive constant, for $v=n/Z$ one has
\begin{equation}\label{eq:taylor}
        f(Zv)=c_0\log v+
              \sum_{1\le j<b}\frac{(-1)^{j-1}c_j}{jv^j}
                        +O(B_*/Z),
\end{equation}
including any fixed number of derivatives in $v$. This proves
the variation assertion. If $B_*\to\infty$, divide by $B_*$
and extract limits of the normalized coefficients.
The derivative of the limiting main term has only finitely
many zeros on the compact interval. Away from arbitrarily
short neighborhoods of them, integration by parts proves
the integral assertion. In the range $B_*\le X^{1/4}$,
comparison with the integral divided by the modulus costs
$O(1+X^{1/4})$ on each progression, as required.

For the other range fix an integer $d>2D+10$. One of the
derivatives of the main term of orders $d,\ldots,d+b-1$
has modulus $\gg B_*$ at every point. Indeed the derivative
of order $d$ multiplied by $v^d$ is a polynomial of degree
less than $b$ in $1/v$ with coefficient norm comparable
to $B_*$. If all the indicated derivatives vanish, this
polynomial has a zero of order at least $b$. Compactness
after normalization gives the bound. The remainder in
\eqref{eq:taylor} preserves it, and the bounds on the next
derivatives allow a partition into boundedly many intervals
with a single order $d'$ working throughout each.

In the progression index the derivative of that order
has modulus comparable to $B_*(q/Z)^{d'}$. With
$N\asymp Z/q$ chosen to cover the length, this lies between
$N^{-d'+1/8}$ and $N^{-1/8}$ for large $X$. The derivative
test of \cite[Section 4.3]{E} applies on every subinterval.
Recall its elementary form. For $d'\ge2$ a derivative of
size $\asymp N^{-v}$ with $\eta\le v\le d'-\eta$,
$0<\eta\le1/4$, gives a bound $O(N^{1-c(d',\eta)})$
on intervals of length at most $N$. At order two use
$O(N^{1-v/2}+N^{v/2})$. In the induction take differences
up to $N^\rho$, $\rho=\min(1-\eta/2,v-\eta/2)$, by van der
Corput's inequality after zero extension. The steps below
$N^{\rho-\eta/4}$ have proportion $O(N^{-\eta/4})$.
On the overlapping interval every other difference has
derivative of order $d'-1$ comparable to the step times
$N^{-v}$ by constant sign of the original derivative.
The admissible margin is at least $\eta/4$. The induction
bound and the diagonal term give a power saving.
This proves the lemma.
\end{proof}

\subsection{The two possible cases}

Suppose for now that $f=\omega$ is a completely multiplicative
phase and $y$ is fast. Use
\begin{equation}\label{eq:params}
     Y=\min(y,\exp(R^2)),\qquad U=\log Y=KR,\qquad
          z=L^{1/4},\qquad \xi=\sqrt{\log K}.
\end{equation}
We have $K\to\infty$ and $K\le R$. In
$F(n)=\omega(S_Y(n))B_0(R_Y(n))$ the weight is
\[
         B_0(e)=\omega(S_y(e))h(R_y(e))B(R_y(e)) .
\]
Both $H_z$ and the scalar $m_z$ are unchanged. Here
$m_z=X^{-1}\sum_{n\le X}F(n)\ov{H_z(n)}$.

For a primitive character of conductor at most $z$ define
\begin{equation}\label{eq:band}
          d(\chi,t)^2=\sum_{z<p\le Y}
                \frac{1-\Re(\omega(p)\ov{\chi(p)}p^{-it})}p .
\end{equation}
After extraction, one of the following holds.
\begin{enumerate}
\item There is a choice $(\chi_*,t_*)$ throughout with
      $d(\chi_*,t_*)^2\le\xi$ and $|t_*|\le X^{D_0}$
      for some fixed $D_0$. Use any such choice. Write
      $H_*=H_z$ and $m_*=m_z$ for this pair.
\item For every fixed $D_0$ there is eventually no such
      choice. Write $H_*=1$ and $m_*=0$.
\end{enumerate}
All primes dividing a candidate conductor are below or
equal to $z$. Thus $H_*$ has modulus one.

\begin{prop}[Local subtraction]\label{prop:subtract}
Let $Z$ range over bases with $|\log(Z/X)|\le C R$ for
any fixed $C$. For integers $b\to\infty$, $b\le Z$, one has
\begin{equation}\label{eq:nil}
 \frac1Z\sum_{Z\le u<2Z}\sup_{I,W}
 \left|\frac1b\sum_{n\in I}(F(n)-m_*H_*(n))W(n)\right|=o(1),
\end{equation}
where $I$ ranges over the subintervals of $[u,u+b)$ and
$W$ over polynomial nilsequences of any fixed bounded
complexity. The arrays are based at the original $X$
throughout the range of $Z$.
\end{prop}

The first part of the proof will give \eqref{eq:nil} for
$F-G$ with $G(n)=\omega(S_Y(n))P_0(R_Y(n))$, where $P_0$
is the projection introduced next. The second part gives
it for $G-m_*H_*$. Only after adding the two errors will
we apply the passage from local cancellation to ordinary
moments at distinct shifts.

\section{Projection on the cofactor}\label{sec:projection}

Consider one cell
\[
         I_j=\{e\ge1:j\le v(e)<j+1\},\qquad
                  v(e)=\log(e/X)/U,\qquad |j|\le10R^3 ,
\]
with integer $j$. We use $e$ for a positive integer and
write imaginary powers of it as $\exp(it\log e)$ where
ambiguity might arise. Put
\[
       \Delta_Y=\prod_{p\le Y}(1-1/p),\qquad
       \nu_j(\{e\})=\frac{\ind_{I_j}(e)\ind_{R_Y(e)=e}}
                               {e U\Delta_Y}.
\]
Here $U\Delta_Y\asymp1$. The choice of width $U$ will let
us use the same orthogonality scale on prime arguments
later. For now fix $D\ge3$ and use modes
\begin{equation}\label{eq:modes}
       H_{\chi,k}(e)=\chi(e)\exp(2\pi i k v(e)),
            \quad |k|\le X^D,\quad \cond(\chi)\le z ,
\end{equation}
with $k\in\Z$ and $\chi$ primitive.

\begin{lem}\label{lem:gram}
In each cell the inner product matrix of the modes for
$\nu_j$ is the identity up to an error $O_{D,B}(L^{-B})$
\emph{per entry} for every fixed $B>0$. Each subinterval of
length $\theta$ in the $v$ variable within the cell has mass
$\theta+O_B(L^{-B})$.
\end{lem}

\begin{proof}
Expand roughness by inclusion-exclusion using squarefree
divisors supported up to $Y$. Truncate at $d\le X^\kappa$
with a sufficiently small fixed $\kappa>0$. For such divisors
and for the tail alike,
$\sum_{e\in I_j,\ d\mid e}1/e\ll(1+U)/d$.
The error from the tail is therefore
\[
     \ll (1+U)X^{-\kappa/U}
             \prod_{p\le Y}(1+p^{-1+1/U})
        \ll (1+U)^2 X^{-\kappa/U}.
\]
The last estimate follows from Mertens and
$\sum_{p\le Y}(p^{1/U}-1)/p\ll1$. This error is smaller
than every fixed inverse power of $L$.

Split into classes for the two conductors and the divisor
and then into dyadic intervals at $Z=X^{1+o(1)}$.
This last relation holds throughout the range of $j$.
On each progression the nonconstant factor before division
by $e$ is a single power of height $t=2\pi(k-k')/U$.
For $|t|\le X^{1/4}$ the counting sum is its integral
divided by the modulus, up to $O(1+X^{1/4})$.
For larger $|t|$ use Lemma~\ref{lem:osc} and the bound
$O(Z/|t|)$ for the integral. In both cases partial summation
with $1/e$ gives an error $O(X^{-c})$ for some $c>0$
independent of $\kappa$ if the modulus is at most $X^{1/10}$.
There are $X^{\kappa+o(1)}$ terms including classes and
dyadic intervals, so choose $\kappa<\min(c/2,1/20)$.

Restore the tail in the densities at the same negligible
cost. Residues modulo the least common multiple of the two
conductors are then uniform on the units, with total density
$\Delta_Y$, because its prime factors are all at most $Y$.
The product of the characters with one conjugated averages
to zero unless they have the same primitive inducer.
For identical characters we are left with
$\int_j^{j+1}\exp(2\pi i(k-k')v)\dd v$. Taking the trivial
mode on subintervals proves the last assertion too.
\end{proof}

\subsection{The modes to keep}

Put $\gamma_0=1/100$ and $\lambda=L^{-\gamma_0}$.
In cell $j$ keep each mode $H_u$ for which
$|c_{uj}|\ge\lambda$, where $c_{uj}=\langle B_0,H_u\rangle_{\nu_j}$
and the inner product is linear in the first entry.
There are at most $3\lambda^{-2}$ such modes. Indeed every
subset of size at most $\lceil3\lambda^{-2}\rceil$
has Gram matrix of norm at most $1+o(1)$ by Lemma~\ref{lem:gram}.
Bessel's inequality on that subset gives a sum of squared
coefficients at most $1+o(1)$. In particular we never take
an operator bound on the full matrix.

Define
\begin{equation}\label{eq:project}
 P_0(e)=\sum_u c_{uj}H_u(e)\quad(e\in I_j),\qquad
 G(n)=\omega(S_Y(n))P_0(R_Y(n)),\qquad r=F-G ,
\end{equation}
setting $P_0$ to zero outside the cells. Sums over $u$ in
a cell are over the retained modes there. We have
\begin{equation}\label{eq:parseval}
     \sum_u|c_{uj}|^2\le2,\quad
     \sum_u|c_{uj}|\ll L^{\gamma_0},\qquad
     \int |P_0|^2\dd\nu_j\ll1 .
\end{equation}
The coefficients of $B_0-P_0$ at \emph{all} the modes
of \eqref{eq:modes} are at most $2\lambda$ in modulus,
by the entrywise bound again.

\begin{lem}\label{lem:mellin}
Uniformly for $|t|\le X^{D-1}$, characters $\chi$ modulo
$q\le z$ and subintervals $I\subset I_j$,
\begin{equation}\label{eq:roughcoeff}
 \left|\sum_{\substack{e\in I\\R_Y(e)=e}}
    (B_0-P_0)(e)\ov{\chi(e)}
       \frac{\exp(-it\log e)}{e}\right|\ll L^{-\gamma_0/2}.
\end{equation}
For any fixed $C$, $|\log(x/X)|\le CR^2$ and any $|a|\le1$
we have
\begin{equation}\label{eq:twist}
  \sup_{|t|\le X^{D-1},\ q\le z,\ \chi\bmod q}
   \left|\frac1x\sum_{n\le x}
                 r(n)a(S_Y(n))\chi(n)n^{it}\right|
                                      \ll L^{-\gamma_0/3}.
\end{equation}
\end{lem}

\begin{proof}
On rough integers the primitive character suffices.
Remove the nearest grid frequency to $t$ in \eqref{eq:modes}.
On the unit interval in $v$ there remains an interval
indicator times a phase of bounded variation, with a
possible jump at the periodic join. Its Fej\'er mean of
order $\lceil L^{10}\rceil$ has sum of absolute coefficients
$O(\log L)$ by the variation bound. At distance $\ge L^{-2}$
from the endpoints and join the error is $O(L^{-2})$.
For instance use the first absolute moment of the kernel,
$O(L^{-10}\log L)$, and its mass $O(L^{-8})$ beyond
$L^{-2}$. On the excluded set Cauchy--Schwarz with
\eqref{eq:parseval} and Lemma~\ref{lem:gram} costs $O(L^{-1})$.
The grid has room for all frequencies since
$|t|U/(2\pi)+L^{10}+2<X^D$. This proves
\eqref{eq:roughcoeff}, including the constant normalization
$U\Delta_Y$.

Up to an upper endpoint $w$ within a cell we may remove
$1/e$ at cost $O(w)$ times the bound by partial summation.
In \eqref{eq:twist} write $n=de$ with $d=S_Y(n)$ and
apply this to the $e$ sum with upper bound at most $x/d$.
The cost is $O(R^3 U L^{-\gamma_0/2})$ since
$\sum_{S_Y(d)=d}1/d=\Delta_Y^{-1}\ll U$.
Above the cells there is no contribution. Below them
either $n\le x\exp(-R^3)$ or $\log d\ge 5R^3 U$.
Off the cells $P_0=0$, so we can discard the former
range directly. The reciprocal mass in the latter is
$O(U\exp(-5R^3))$ by Rankin's trick at $1/U$ and
$\prod_{p\le Y}(1-p^{-1+1/U})^{-1}\ll U$.
This proves \eqref{eq:twist}.
\end{proof}

\subsection{Mean square in the presence of marks}

We will need a bound at every base, even after several
changes of the length. The marks used below count divisors
built out of a fixed number of primes up to $Y$.
They have nonnegative coefficients.

\begin{lem}\label{lem:marked}
Let $\Omega(n)=\sum_{m\mid n}\lambda_m$ where $\lambda_m\ge0$
and $m$ in the support is a product of at most $b$ primes
up to $Y$, counted with multiplicity. For $Z\ge1$,
\begin{equation}\label{eq:marked}
  \frac1Z\sum_{Z\le n\le2Z}(1+|G(n)|^2+|r(n)|^2)\Omega(n)
                         \ll_b\sum_m\frac{\lambda_m}m .
\end{equation}
The unmarked bound has an absolute constant.
\end{lem}

\begin{proof}
For $D_1>0$ we first have
\begin{equation}\label{eq:decay}
 \frac1{D_1}\sum_{\substack{D_1\le d\le2D_1\\S_Y(d)=d}}\Omega(d)
 \ll_b(1+\log^+D_1/U)^{-3}\sum_m\frac{\lambda_m}m .
\end{equation}
Take out $m$ and put $D_2=D_1/m$. There are no terms
if $D_2<1/2$. Otherwise count smooth integers in
$[D_2,2D_2]$ using the third moment of
$1+\log S_Y(n)/U$ on the prefix up to $2D_2$.
This moment is bounded uniformly. Indeed
$\log S_Y(n)=\sum_{p\le Y}\sum_{\ell\ge1}(\log p)\ind_{p^\ell\mid n}$,
so every product has a positive divisor expansion and its
prefix mean is at most the mean on Haar integers. Under Haar
the valuations are independent with tails $p^{-\ell}$.
The required bounds follow from
$\sum_{p\le Y}(\log p)^j/p\ll_j U^j$ for $1\le j\le3$.
Use $\log m\le bU$ to obtain \eqref{eq:decay}.

Fix $e=R_Y(n)$ in the term for $|G|^2$. Then $\Omega(de)=\Omega(d)$
and we may use \eqref{eq:decay} with $D_1=Z/e$. In any cell
the sum of $|P_0(e)|^2/e$ over rough $e$ is bounded by
\eqref{eq:parseval}. For cells meeting $e\le2Z$ the suprema
of $(1+\log^+(Z/e)/U)^{-3}$ are summable with bounded sum,
since the cells have logarithmic width $U$. This proves the
estimate for $G$. Counting multiples suffices for the term
one and $|F|\le1$ gives the estimate for $r$.
\end{proof}

\section{Local estimates for the unbounded remainder}\label{sec:terminal}

In this section E denotes \cite{E} and V denotes
\cite{Vhex}. Theorem 10.1 of E concerns disk-valued inputs
with a longer dilation range. We need the nilsequence part
of its proof for $r$ in \eqref{eq:project}. We give the
transfer in detail, since simply dividing by the pointwise
bound $O(L^{\gamma_0})$ would lose the estimate at the
initial length.

The fixed test class consists of $W(n)=W_0(g(n)\Gamma)$
on connected simply connected nilpotent groups with
cocompact lattices, with connected rational filtrations
$G=G_0=G_1\supset\cdots\supset G_{d+1}=\{1\}$ and
$[G_i,G_j]\subset G_{i+j}$. Use adapted Mal'cev bases and
polynomial sequences for the filtration. We bound dimension,
degree, rationality, and the Lipschitz norm of $W_0$,
with $|W_0|\le1$. At fixed accuracy a finite list of spaces
and observables suffices by rationality and compactness
as in V, Section A.16. The error of uniform approximation
costs a bounded multiple of its accuracy in the desired
average by \eqref{eq:marked}. The polynomial orbits may
vary freely.

\begin{prop}\label{prop:r}
Fix a test class as in \eqref{eq:nil}, a base range constant
$C$ and $\epsilon_0>0$. For every sufficiently large
\emph{fixed} projection exponent $D$, the limit superior
of the left side of \eqref{eq:nil} with $r$ in place of
$F-m_*H_*$ is at most $\epsilon_0$.
\end{prop}

\subsection{The marks at the final length}

The two properties of the projection we use, besides
Lemma~\ref{lem:marked}, are \eqref{eq:twist} and the identity
\begin{equation}\label{eq:exact}
           r(pn)=\omega(p)r(n)\qquad(p\le Y,\ n\in\N).
\end{equation}
In particular \eqref{eq:exact} holds for every fixed power
of $L$ as an eventual upper bound on the primes.

We first prove the estimate needed at the end of the
length changes. The symbols $P,Q$ below are prime scales.
Take $|\log(Z/X)|\le C R^2$ and
\begin{equation}\label{eq:last}
  L^a\le P\le(\log Z)^2,\quad
  (\log Z)^{B_0}\le Q\le L^{B'},\qquad
  Q^{20}\le b\le\exp(C_* (\log\log Z)^2),
\end{equation}
where $a>0$, $B_0$ sufficiently large, $B'>B_0$ and
$C,C_*$ are fixed. Let $\cP$ be a subset of the primes
in $[P,2P)$ with $V_P=\sum_{p\in\cP}1/p\ge(\log\log Z)^{-5}$,
and $\cQ$ the primes in $[Q,2Q)$ with $V_Q=\sum_{q\in\cQ}1/q$.
For a fixed integer $j\ge0$ form the marks
\[
   \nu(n)=V_P^{-j}\sum_{p_1,\ldots,p_j\in\cP}
                          \ind_{p_1\cdots p_j\mid n},\qquad
   W_Q(n)=V_Q^{-1}\sum_{q\in\cQ}\ind_{q\mid n}.
\]
Tuples are ordered with repetitions. For $j=0$ put $\nu=1$.
The notation $\nu$ here is separate from the cell measures.
Writing $f_0=r\nu W_Q$, we claim that for some $\eta>0$
and $T=P^\eta$,
\begin{equation}\label{eq:terminal}
  \frac1{Zb}\sum_{Z\le u<2Z}\sup_{I,\psi_0,W}
       \left|\sum_{n\in I}f_0(n)\psi_0(n)W(n)\right|
                                                       \ll T^{-1}.
\end{equation}
Here $I\subset[u,u+b)$, the periodic factor is bounded by one
with period at most $T$, and we use V, Theorem A.16's class
of nilsequences with fixed dimension and ordinary polynomial
degree bounds in logarithmic coordinates, rationality and
Lipschitz constant at most $T$ and modulus at most one.
The exponent $\eta$ can depend on the fixed bounds.
We take $D$ sufficiently large for this assertion.
In the following proof we indicate how to choose it before
taking the limit in $X$.

For $\Omega=\nu,W_Q$ or $\nu W_Q$ the right side of
\eqref{eq:marked} without its implicit constant is one.
For $\Omega$ any fixed product of powers of these marks
it is $R^{O(1)}=P^{o(1)}$. Indeed, group equal primes
in the expansion, using the least common multiple for each
product of divisibility tests. Each distinct prime costs
at most its reciprocal, and inverse powers of $V_P,V_Q$
cost powers of $R$. In particular, on dyadic intervals,
\begin{equation}\label{eq:norms}
  \sum_{n\asymp Z}|f_0(n)|\ll Z,\quad
  \sum_{n\asymp Z}|f_0(n)|^2\ll ZP^{o(1)},\qquad
  \sum_{m\asymp Z/Q}|r(m)|^2\nu(m)\ll Z/Q.
\end{equation}
The first estimate uses weighted Cauchy--Schwarz.
Estimates for the marks alone, including V, (A.72)--(A.73),
apply in \eqref{eq:last} without changes.

\subsection{Common logarithmic phases}

For any fixed $C_2>0$, with $\eta$ sufficiently small,
the sum on disjoint $b$-blocks of the maximal absolute
subinterval sums against $\psi_0(n)n^{i\tau}$ is
$O(ZT^{-C_2})$. Here $\tau$ is common, bounded by a fixed
power of $X$, and the periods, now up to $T^{C_2}$, may
vary between blocks. To see this, sum over moduli and classes,
taking $T^{C_2}<\min(P,z)$. Remove the gcd $g_0$ of the
class with the modulus and expand in characters $\chi$ on
the reduced classes. The marks do not change and
$r(g_0n)=\omega(g_0)r(n)$. With $Z'=Z/g_0$, $b'=b/g_0$
the two Dirichlet polynomials are
\begin{align*}
    D_1(t)&=(QV_Q)^{-1}\sum_{q\in\cQ}\omega(q)\chi(q)q^{it},\\
    D_2(t)&=\frac Q{Z'}\sum_{Z'/(5Q)\le n\le4Z'/Q}
                           r(n)\chi(n)\nu(n)n^{it}.
\end{align*}
Indeed removing $q$ from $W_Q$ uses \eqref{eq:exact} also
on its multiples, and $\nu(qn)=\nu(n)$.

For any sufficiently large fixed $D_1'$ with $D>D_1'+1$,
\begin{equation}\label{eq:d2}
 \sup_{|t|\le X^{D_1'}}|D_2(t)|\ll L^{-\gamma_0/3},\qquad
        \int_J |D_2(t)|^2\dd t\ll (1+|J|Q/Z')P^{o(1)}
\end{equation}
for every real interval $J$ in the second estimate.
For the first, expand $\nu$ and extract each tuple product
$d$ by \eqref{eq:exact}. The reciprocal rescaling weights
sum to one even with repetitions. The new endpoints have
logarithm $\log X+O(R^2)$, so \eqref{eq:twist} applies
with $a=1$. For the second use V, (A.48), the separated
frequency mean square estimate, with \eqref{eq:marked} for
$\nu^2$. Both polynomials are bounded absolutely by first
moments, for $D_2$ by weighted Cauchy--Schwarz.

For completeness the large-values argument for $D_1$ is
as follows. On primes give $q$ mass
$\rho_0(q/Q)(\log Q)/Q$, with $\rho_0$ a fixed smooth
nonnegative cutoff supported in $(1/2,3)$ and one on $[1,2]$.
For $N$ points $t_i$ separated by at least one in
$[-X^{D_1'},X^{D_1'}]$, the Gram entries of $q^{-it_i}$
are $O((1+|t_i-t_j|)^{-2}+L^{-5})$ by \eqref{eq:pnt}
and two integrations by parts, since $B_0$ is large.
Row summation and duality give
$\sum_i|D_1(t_i)|^2\ll1+NL^{-5}$. On $|D_1|>L^{-1}$ this
forces $N\ll L^2$, so integration over translates of $\Z$
bounds the integral of $|D_1|^2$ on this set in the given
range by $O(1)$.

For $0\le v\le4b'/Z'$, Plancherel in $\log x$ as in E, (10.6),
bounds
\begin{align*}
  &\int_{Z'/2}^{3Z'}\left|\frac1{b'}\sum_{x<n\le e^vx}
               f_0(n)\chi(n)n^{i\tau}\right|^2\frac{\dd x}x\\
  &\hspace{20mm}\ll\int_\R
         \frac{|D_1(\tau-u)D_2(\tau-u)|^2}{1+(ub'/Z')^2}\dd u .
\end{align*}
The cofactor range covers all terms of the sum. Extend the
convolution integral to all logarithms of $x$ and use
$\min(v,2/|u|)$ for the Fourier transform of the interval.
Take $D_1'$ large compared with the exponent for $\tau$
and at least six. The tail $|u|>X^{D_1'-1}$ is $O(X^{-1})$.
On the large-values set use the first estimate in
\eqref{eq:d2}, and elsewhere use the second on the interval
of radius $Z'/b'$ and dyadically outwards, with $b'\ge Q^2$.
We get $O(L^{-2\gamma_0/3}+L^{-2}P^{o(1)})=O(P^{-c_1})$
for a fixed $c_1>0$.

For the maximal estimate put $\theta=P^{-c_1/10}$, reducing
$c_1$ if necessary. For each prefix average the starting
point backwards over $\theta b'$ and round the logarithmic
length to mesh $\theta b'/Z'$. For each of $O(1/\theta)$
lengths there is bounded overlap in the starting points.
Cauchy--Schwarz gives a total
$O(Z'\theta^{-2}P^{-c_1/2})$ before summing the classes.
The endpoint strips of the maximizing prefixes have bounded
overlap and total length $O(\theta Z')$. Their contribution
is $O(Z'\sqrt\theta P^{o(1)})$ by \eqref{eq:norms} at
$Z'$. Taking differences and summing over classes, moduli
and characters costs at most a fixed power of $T$ depending
on $C_2$. Choose $\eta$ to absorb it.

\subsection{Comparison of orbits}

We specify the transfer of the rest of E, Lemma 10.2 and V,
Sections A.33--A.34. The same geometric part is described
in \cite[proof of Lemma 14.2]{Erase}. All three arguments
use polynomial losses in $T$ at fixed dimension and degree.
In this paragraph a significant lower bound means at least
$T^{-O(1)}$ in the indicated normalization.

Suppose the left side of \eqref{eq:terminal} exceeds $1/T$.
For a block of length $b$ write $M(u)$ for the average of
$|f_0|$ on it. The mean of $M(u)^2$ is $O(P^{o(1)})$ by
\eqref{eq:norms}. Blocks with $M(u)>T^4$ contribute
$O(T^{-4}P^{o(1)})$ and may be removed. We can also remove
blocks where $\nu W_Q$ has mean greater than two if needed.
Their proportion is $O(P^{-c_2})$ by V, (A.73), and
Cauchy--Schwarz with the same second moment controls their
contribution. The remaining blocks with correlation at least
$b/(3T)$ have significant density among the starts. Greedy
separation gives a significant fraction of $Z/(100b)$
blocks at separation at least $100b$. Thus one may restrict
to one rational group model and one class per block as in
V, with polynomial losses. Every approximation on a retained
block at precision $T^{-C_3}$ costs at most $b T^{4-C_3}$.
We can take $C_3$ as large a fixed constant as needed.
This gives the stability under approximation formerly
obtained from a pointwise majorant by $\nu W_Q$.

Let $A_1$ be the union of the selected tests including
cutoffs, classes and aligning phases, zero elsewhere.
With $N=|\cQ|$, a significant correlation relative to $Z$
has the exact form
\[
               V_Q^{-1}\sum_m r(m)\nu(m)
                              \sum_{q\in\cQ}\omega(q)A_1(qm).
\]
By the last bound of \eqref{eq:norms} this implies
\begin{equation}\label{eq:edges}
       \sum_{m\asymp Z/Q}\nu(m)
               \left|\sum_{q\in\cQ}\omega(q)A_1(qm)\right|^2
                          \gg T^{-O(1)}(Z/Q)N^2 .
\end{equation}
Here $QV_Q\asymp N$. Expand the square. For each pair of
primes the factor $\omega(q)\ov{\omega(p)}$ has modulus one.
The product of tests on each block of length comparable
to $b/Q$ consists of boundedly many pieces with polynomial
complexity in $T$, by separation. V, Lemma A.18 and (A.73)
remove $\nu$ at cost $O(P^{-c_4}(Z/Q)N^2)$ for some fixed
$c_4>0$ after reducing $\eta$. Indeed $b/Q\ge P$,
$3b/Q\le\exp((\log\log Z)^3)$ and each disjoint block is
contained in a comparable number of sliding blocks of three
times its length, with bounded multiplicity for each start.
No factor of $r$ is present in this application.

Grouping by overlaps and taking absolute values now gives
the graph used in V, Section A.34. With $Y'=Z/(100b)$ and
starts $100b\,x,100b\,y$ there are significantly many edges
relative to $Y'N^2$, with $|px-qy|\le Q/10$ and correlations
significant relative to $b/Q$. Each pair of labels has
$O(Y')$ possible overlaps by separation and each overlap
has length at most $b/Q+1$. These estimates prove the edge
count by thresholding. The phases on the prime labels
have disappeared. The comparison holds again if the tests are first
restricted or Fourier components are selected, provided
the significant correlation is retained. The selection
may use the signed sequence. After selection Cauchy--Schwarz
removes it from the edge tests.

To recall the use of these inputs, in the abelian case
one selects Fourier modes before forming the edges. The
scalar synchronization of V, Theorem A.14 gives a common
logarithmic phase on significantly many vertices, with
periodic and bounded-variation factors of polynomial cost.
Partial summation contradicts the preceding common-phase
estimate. Dimension zero uses the same estimate at height
zero. In positive nonabelian dimension the vertical Fourier
reduction, horizontal relation test and subdirect product
argument of V, pp.~95--97, use the unweighted edge
correlations and V, Theorem A.17. A dimension drop on
significantly many original vertices gives another correlation
on the selected blocks with lower dimension, possibly with
subintervals and residue restrictions. These operations
keep $f_0$ unchanged. Uniform approximations have the
polynomial cost just checked. All further comparisons on an
edge concern the two polynomial orbits alone. The passage
to a sliding estimate at length $3b$ uses containment as
in \cite[Section 14.1]{Erase}. Discarding the first or last
bounded number of blocks costs $O(T^4 b)=o(ZT^{-C_3})$
for each fixed $C_3$. The prime scales in \eqref{eq:last}
satisfy V's original ranges, including
$Q\ge(\log Y')^{B_0/2}$ and $(100b)\ge Q^{20}$.
Heights in the scalar synchronization are bounded by a
fixed power of $X$ before $\eta$ is decreased, since the
bound is polynomial in $T$ times a fixed power of $Y'$.
More explicitly, the density parameter of V, Theorem A.14
is at least $T^{-C_4}$ and its coefficient error parameter is
at most $T^{C_4}$ for some fixed $C_4$. The requirements
$\delta\ge N^{-c'}$ and $100b\ge Q^5 T^{C_4}$ are met by
decreasing $\eta$, since $P\le(\log Z)^2$ and
$N\asymp Q/\log Q$. The same choice can ensure every
fixed power of $T$ needed in V, Theorem A.17 is smaller
than the prescribed power of $N$.
At each dimension drop we may enlarge the fixed degree
and length bounds. There are only finitely many drops.
Choose $\eta$ smaller than the exponents obtained at smaller
dimensions divided by the fixed powers needed in the reduction,
and decrease it for \eqref{eq:edges} and the common-phase bound.
This verifies all changes to the argument of E, Lemma 10.2,
and proves \eqref{eq:terminal}.

\subsection{Connecting back to arbitrary lengths}

\begin{proof}[Proof of Proposition~\ref{prop:r}]
We detail the dependence of the length changes on the array.
In the harmonic pairing $\langle f,A\rangle=\sum f(n)\ov{A(n)}/n$
use cost one tests given on each aligned block by the closed
convex hull of zero and the nilsequences from the fixed list,
cut to intervals and multiplied by unit constants.
Cost $K_0$ allows scaling by $K_0$. The support window
$I(Z,v)$ is $|\log_2(n/Z)|\le v$.

Suppose the left side for $r$ exceeds $\epsilon_0$
along an unbounded sequence at input base $Z_0$,
$|\log(Z_0/X)|\le CR$, and length $b_{\rm in}\to\infty$.
Use the target lengths of E, Section 10.3. For
$L_0=\log Z_0$, $R_0=\log L_0$, start with $R_0^{12}$
and prepend $(\log_2 D')^{15}$ while the current first
target $D'$ exceeds $b_{\rm in}$. Round the initial target
down to an integer and reach each next one by the largest
power of two factor possible without exceeding it.
The initial length tends to infinity and is at most $b_{\rm in}$.
Cutting sliding tests into these aligned blocks gives a cost
one pairing bounded below at $Z_0$ or $2Z_0$ in radius one.
Each block is used by at most $2b_{\rm in}$ starts. Freezing
the harmonic weight is permitted by \eqref{eq:marked}.

The lower bound at this point can be taken independently
of $D$ by the absolute unmarked estimate. We first approximate
the observables to fixed accuracy in terms of $\epsilon_0$,
so the list is independent of $D$ as well.

Before changing lengths take the two full ranges of E,
Section 10.3, in $[L_0^a,L_0^{1/3})$ and
$[L_0^B,L_0^{B'})$, $B>2B_0$. The first is partitioned
into bands of ratio at most $2^{\xi_0}$ with even endpoints
as there, the second into doubling bands, omitting incomplete
last bands. Here $\xi_0=\delta^{10}$, where
$\delta=(\log\log\log b_*)^{-c_0/100}$ for the last rounded
target $b_*\asymp R_0^{12}$ and the constant $c_0$ in V, (A.1).
The union masses $m_1,m_2$ in reciprocal primes tend to
$\log(1/(3a))$ and $\log(B'/B)$. Write $W_1,W_2$ for the
divisor counts on these unions divided by their masses.
Inserting $W_1W_2$ costs at most the product of the harmonic
norms of $r$ and $1-W_1W_2$ on the window. The first is
bounded absolutely. The second squared is
$O(1/m_1+1/m_2+1/(m_1m_2))+o(1)$ by expansion and counting
multiples, using disjoint ranges and polylogarithmic moduli.
Thus $a$ small and $B'$ large retain a fixed lower bound.

By Lemma~\ref{lem:marked} with $W_1^2W_2^2$ the harmonic
norm of $rW_1W_2$ on every $I(Z,4)$ is bounded absolutely
for $m_1,m_2\ge1$. The reciprocal sum in that lemma is at
most $(1+1/m_1)(1+1/m_2)$. The same bound holds with
either mark omitted. Divide all the signed arrays by a
single fixed constant so these norms are at most ten.

The use of E, (10.4) now has exactly its stated hypotheses.
The primes up to $\exp((\log\log Z)^{0.97})$ preserve both
marks and satisfy \eqref{eq:exact} at every intermediate
base. Each step exponent is between half and three times
the current length to the power $1/15$. The thresholds
in E, (10.4) decrease by at least a factor two eventually,
so the support radius increases by $o(1)$ in total.
At length $b_*$ the pairing is at least $\delta$.
Convexity selects a first-range band with pairing at least
$\delta/2$ and $V_P\gg \xi_0/\log P\gg R^{-2}$.
As in E, (10.10), use the levels $rW_2\nu_j$ with the
chosen tuple mark of order $j$, and at levels $j\ge1$
length $b_*P^{j-1}$. For lower and upper tests the exact
identity is
\[
 \langle rW_2\nu_j,A\rangle=\langle rW_2\nu_{j-1},U_0 A\rangle,
 \qquad U_0 A(m)=\sum_{p\in\cP}
                    \frac{\ov{\omega(p)}}{p V_P}A(pm).
\]
This follows by removing the last prime of the tuple.
It uses \eqref{eq:exact} and includes repeated labels.

Choose $J$ fixed with $(J-1)a\ge 30 B'$. The level zero
pairing is bounded by ten times the test norm. At level
$J$ average \eqref{eq:terminal} over the doubling bands
of $W_2$ with their reciprocal weights. All the bases have
logarithm $\log X+O(R)$, the length is at least $Q^{30}$
for the band being used and its logarithm is $O(R)$.
Fixed changes in the range constants in \eqref{eq:last}
are harmless. Pass to aligned blocks by containment in
sliding intervals of triple length and insert the harmonic
weight by partial summation. The result is
$O(\exp(\sqrt{\delta^{-100}})P^{-c_5})$ for tests of
cost up to $\exp(\sqrt{\delta^{-100}})$ and radius three,
for some fixed $c_5>0$. This is below $\exp(-R_0^{1/2})$
eventually.

These are the two endpoint bounds in the finite iteration
at the end of E, Section 10.3. Its other inputs are the
displayed identity and the test estimates E, (10.3), which
are independent of the signed array. Indeed the interior
pairings at norm at most one and half the logarithmic cost
allowance are bounded by twenty by lowering at most $J$
times. The weights $\rho_p=1/(pV_P)$ in the selected
band are comparable to the uniform weights there, and
at most $O(\xi_0^{-1})$ times the uniform weights on the
full dyadic band, by the prime number theorem with classical
error. Also $b_*^{1/20}\le\log P\le b_*^{1/10}$ and
$P\le\sqrt{\log Z}$ at these levels. These check the
remaining band hypotheses in E, (10.3).
The iteration increases a normalized pairing in
$\lceil\delta^{-5}\rceil$ steps by at least
$\exp(c_J/\delta)$, against an upper bound $20(2/\delta^2)^J$.
The total support enlargement is $O(\delta^5)$ and the
logarithmic cost used is $O_J(\delta^{-5}\log(1/\delta))$.
This gives the same contradiction.

For clarity, the parameter choices can be made in the
following order. The initial lower bound fixes the accuracy
of the observable list and the ranges $a,B,B'$, hence $J$.
The constants in Lemma~\ref{lem:marked} for these fixed
numbers of primes are independent of $D$ once $X$ is large
for that $D$. The finitely many dimension drops in the
terminal argument give a fixed list of degree bounds.
At degree $k'$ the height in V, Theorem A.14 is at most a
fixed power of $T$ times $(Y')^{k'+1}$, hence at most
$X^{k'+2}$ eventually. The common-phase proof therefore
needs only finitely many exponents $D_1'$ in \eqref{eq:d2}.
Take $D$ above all of them plus one. The losses polynomial
in $T$ are absorbed by taking $\eta$ small with these data
fixed. Enlarging the fixed $D$ changes only how late the
projection estimates hold. This proves the proposition.
\end{proof}

\section{Keeping the large powers while sampling divisors}
\label{sec:sampling}

For $a=S_z(n)$ and a positive integer $D'$ supported on
$z<p\le Y$, put
\[
       s(n,D')=\frac{\log(n/(aD'X))}U,\qquad
                         j(n,D')=\lfloor s(n,D')\rfloor .
\]
With $j=j(n,D')$, define
\begin{equation}\label{eq:GD}
      G_{D'}(n)=\omega(aD')\sum_u c_{uj}\chi_u(n/a)
                          \ov{\chi_u(D')}
                       \exp(2\pi i k_u s(n,D')) .
\end{equation}
Empty cells give zero. We have
$G(n)=G_{S_Y(n)/S_z(n)}(n)$. The right side of \eqref{eq:GD}
also makes sense when $D'$ does not divide $n$, since every
character in the sum is a unit on $D'$. We use this extension
to draw
\begin{equation}\label{eq:draw}
          D'=\prod_{z<p\le Y}p^{V_p},\qquad
                  \Prb(V_p\ge l)=p^{-l}\quad(l\ge0),
\end{equation}
independently at every prime and independently of $n$.
Write $M_0(n)=\E_{D'}G_{D'}(n)$.

\begin{lem}[Conditional sampling]\label{lem:sample}
Fix distinct integer shifts $a_i'$ for $1\le i\le b$. Let $n$
be uniform in a dyadic interval $[Z,2Z)$,
$|\log(Z/X)|\le CR$. For each $i$ keep $H_*(n+a_i')$
and replace $G(n+a_i')$ by $G_{D_i}(n+a_i')$ with the $D_i$
independent copies of \eqref{eq:draw}. The change of
expectation is $o(1)$ for tests on the $2b$ complex entries
bounded by $O(L^{2\gamma_0})$ with Lipschitz constant at
most a fixed power of $L$ on the relevant polydisc
$|G|\ll L^{\gamma_0}$, $|H_*|\le1$.
The tests may depend on $X$ but have no further dependence on $n$.
In particular
\begin{equation}\label{eq:Dmoment}
           \frac1Z\sum_{Z\le n<2Z}\E_{D'}|G_{D'}(n)|^2\ll1 .
\end{equation}
\end{lem}

\begin{proof}
We first replace the intermediate divisors by the \emph{joint}
law of valuations at the shifted points of a Haar integer
independent of $n$. At each prime this uses one Haar coordinate
for all the shifts. The precision in this step can be any fixed
inverse power of $L$.

\subsect{Divisibility conditions}
At each shifted integer $m=n+a_i'$ expand the conditions for
$a=S_z(m)$ and $D'=S_Y(m)/S_z(m)$ in divisors. For instance
\[
   \ind_{S_Y(m)/S_z(m)=D'}=
     \sum_{\substack{D'e\mid m\\p\mid e\Rightarrow z<p\le Y}}\mu(e)
\]
for $D'$ supported in that range, with $\mu$ the M\"obius
function. The same identity on primes up to $z$ determines $a$.
For all character evaluations we need only $m/a\bmod W_0$,
where $W_0=\operatorname{lcm}(1,\ldots,\lfloor z\rfloor)
\le\exp(O(z))=X^{o(1)}$. This datum is specified by a residue
modulo $aW_0$. It uses only primes up to $z$.
For the comparison we sum over these classes even in the
expanded expression, where $a\mid m$ always holds.

In each expansion we may truncate the dividing product
(such as $D'e$) at $X^\kappa$, $\kappa=L^{-1/4}$.
For a prime range $\cP_1$ the total absolute coefficient
at $m$ is at most
\[
       Z_1(m)=\prod_{p\in\cP_1}(1+2v_p(m))p^{v_p(m)/U},
\]
and the tail at most $X^{-\kappa/U} Z_1(m)$, by applying
the power $1/U$ to the dividing product. Each fixed
positive integer power of $Z_1$ has mean at most $U^{O(1)}$
both on this shifted interval and under Haar.
Indeed the local function increases with the valuation,
so expansion in divisibility tests has nonnegative
coefficients. A prefix mean is bounded by the Haar mean,
and the shifted interval is covered by a comparable prefix.
In each local mean the term of valuation one is $O(1/p)$
since $p^{1/U}\le e$. The higher terms obey the same bound
in total for fixed moment order and large $U$, by a geometric
series with polynomial factors. Multiplication and Mertens
give the claim. H\"older over the fixed number of shifts
controls the product. On the Haar comparison side the two
ranges now use separate variables, with the same estimates.
This proves the error assertion since
$\kappa L/U\gg L^{3/4}/R^2$. The total number of tuples of
retained divisor indices and classes is $X^{o(1)}$.

\subsect{The phases left on a progression}
For each such tuple split the dyadic interval at changes
of cell. There are boundedly many pieces, since
$\log(n+a_i')$ varies by $O(1)$ at each shift.
The remaining variables of the test are functions of
\[
 \exp(it_\ell\log(n+a_i')),\quad
 \exp(it_*\log(n+a_i')),\qquad t_\ell=2\pi k_\ell/U ,
\]
omitting the second type in the zero case. The factors
arising from the classes, divisors and $X$ are fixed.
There are at most $L^{3\gamma_0}$ angles for all large $X$,
even on including all cells. By \eqref{eq:parseval} the
Lipschitz constant in the sum metric on the angles is
polynomial in $L$. The formulas on nonunit classes in
the expansion remain in the same polydisc, using the zero
values of the characters if necessary.

Convolve on the torus with the product of Fej\'er kernels
of order $\lceil L^{C_3}\rceil$. The uniform error is at
most the Lipschitz constant times $L^{3\gamma_0}$ times
$O(C_3\log L/L^{C_3})$. Thus any inverse power accuracy
is available. Sum this error with the \emph{absolute mass}
of the divisor conditions, $U^{O(1)}$ as just proved.
There is exactly one class for each specified quotient,
and each integer is in just one piece of the partition.
The uniform error is incurred before expanding in monomials.
The sum of absolute Fourier coefficients is $X^{o(1)}$,
since the number of terms is at most
$(2\lceil L^{C_3}\rceil+1)^{L^{3\gamma_0}}$.

Each monomial is a product of shifted powers as in
Lemma~\ref{lem:osc} with heights bounded by a fixed power
of $X$ at fixed projection exponent. The small-prime
conditions and the intermediate-prime conditions each give
a progression or an incompatibility. In the compatible case
the two moduli are coprime, each $X^{o(1)}$. In the slow
range of Lemma~\ref{lem:osc}, both the sum on the common
progression and the sum on the small-prime progression
times the density of the intermediate one equal the integral
times the same density, up to $O(1+X^{1/4})$. In the other
range both have a power saving. The normalized errors are
summable over the $X^{o(1)}$ terms, even after accounting
for $Z/X=X^{o(1)}$. The second sum is exactly the comparison
with joint Haar data once the expansions are undone.

\subsect{Independence between shifts}
For $p>z$ the shifts are distinct modulo $p$ eventually.
Under Haar at most one of their values is divisible by $p$.
Independent draws have probability $O_b(p^{-2})$ of at least
two hits, and probabilities for no hit and a specified single
hit differing from the actual ones by $O_b(p^{-2})$.
Conditional on a single hit its valuation has the same
geometric tail in both laws. The total variation distance
summed over the primes is $O_b(1/z)$. Our tests cost at
most $O(L^{2\gamma_0})$, with $2\gamma_0<1/4$.
This proves the comparison. Apply it at a single shift
to the squared modulus and use Lemma~\ref{lem:marked} to
obtain \eqref{eq:Dmoment}.
\end{proof}

\subsection{What is left on a block}

We claim that for any bounded $b_X$, the conclusion
\eqref{eq:nil} holds for $G-b_X H_*$ if
\begin{equation}\label{eq:conditional}
      \sup_{|\log(Z/X)|\le CR}
        \frac1Z\sum_{Z\le n<2Z}|M_0(n)-b_X H_*(n)|=o(1)
\end{equation}
for every fixed $C$. First take blocks of a fixed integer
length $b$. The supremum of the normalized absolute
pairings on a block is Lipschitz in the entries and
$O(L^{\gamma_0})$. Translate the orbits to the beginning
of the block, so this test has no further dependence on the
starting point. Apply Lemma~\ref{lem:sample}, retaining the
$H_*$ values at all positions. In the new experiment the
fluctuations
\[
              G_{D_i}(n+i)-M_0(n+i),\qquad 0\le i<b ,
\]
are independent and centered conditional on $n$.
We have made no replacement in a test involving $M_0$ itself.

Truncate $G_{D_i}$ at modulus $A_2$ and center again.
The cost in the average of the maximum is $O(1/A_2)$
by \eqref{eq:Dmoment}. At fixed accuracy use a finite
list of observables as in Section~\ref{sec:terminal}.
For this list the words of length $b$ admit a net at
accuracy $1/b$ of size $b^{O(1)}$ by the polynomial orbit
covering estimate in \cite[Section A.1]{Vhex}. Include
all subintervals. By the exponential moment inequality
for sums of independent bounded centered variables,
applied separately to real and imaginary parts, the
expected maximum divided by $b$ is
$O(A_2\sqrt{\log(2b)/b})$ plus the net cost $O(A_2/b)$.
The error from the finite observable list is bounded by
a constant times its accuracy by \eqref{eq:Dmoment}.
Let $X\to\infty$, $b\to\infty$, $A_2\to\infty$ and then
the accuracy tend to zero. The conditional means cost
$o(1)$ by \eqref{eq:conditional}.

To pass to an arbitrary divergent length, cut each test
into consecutive pieces of length $b$ and an end piece.
Restrictions and translations remain in the test class.
For each full piece the starting points form a translate
of the original range, covered by a bounded number of
neighboring dyadic intervals. The end costs $O(b)$
in mean before division by the growing length by
\eqref{eq:marked}. This proves the claim.

\section{Why only one twist remains}\label{sec:selection}

It remains to evaluate $M_0(n)$. Use the same cells,
modes and coefficients at every base $Z$. All the $O(1)$
bounds for mean errors in this section are uniform over
$|\log(Z/X)|\le CR$, for each fixed $C$.

\subsection{Marking a high prime}

For fixed $0<\epsilon<1/2$, let
\[
 \cQ=\{q\text{ prime}:Y^\epsilon<q\le Y\},\qquad
 V=\sum_{q\in\cQ}1/q=\log(1/\epsilon)+o(1),\qquad
 W_1(D')=\frac1V\sum_{q\in\cQ}\ind_{q\mid D'}.
\]
All these primes exceed $z$ eventually. Replacing $M_0$
by $\E_{D'}W_1(D')G_{D'}$ costs $O(V^{-1/2})$ in mean
absolute value by Cauchy--Schwarz, \eqref{eq:Dmoment}
and the variance of the independent divisor count.
In this expression retain only $|j(n,D')|\le J$ for a
fixed large $J$. The cost is $O_{\epsilon,C}(J^{-1/4})$.
Indeed $\E\log D'\ll U$ and $\log a=\log S_z(n)$ has
mean $O(\log z)$ by counting multiples. The discarded
probability is $O_C(1/J)$ and $W_1$ has bounded fourth
moment for fixed $\epsilon$. Use H\"older with the second
moment of $G_{D'}$.

Conditionally on $q\mid D'$, the quotient $D'/q$
has exactly the original law of $D'$. With $s=s(n,D')$,
$v_q=\log q/U$, the marked expression after truncation equals
\begin{multline}\label{eq:highmark}
  \omega(a)\E_{D'}\left[\omega(D')
     \sum_{|j|\le J}\sum_u
       c_{uj}\chi_u(n/a)\ov{\chi_u(D')}\exp(2\pi i k_u s)\right.\\
     \left.{}\cdot\frac1V\sum_{q\in\cQ}
        \frac{\omega(q)\ov{\chi_u(q)}\exp(-2\pi i k_u v_q)}q
                         \ind_{[j,j+1)}(s-v_q)\right].
\end{multline}
In this expression $u$ ranges over the modes of cell $j$.
A direct bound for the sum of absolute coefficients would
lose a power of $L$.

\begin{lem}\label{lem:bessel}
For arbitrary complex $d_u$ on the distinct retained modes
in any one cell,
\begin{equation}\label{eq:bessel}
     \frac1V\sum_{q\in\cQ}\frac1q
         \left|\sum_u d_u\chi_u(q)\exp(2\pi i k_u v_q)\right|^2
                                      \ll_\epsilon\sum_u|d_u|^2 .
\end{equation}
\end{lem}

\begin{proof}
By \eqref{eq:pnt} its Gram entries are
\[
  \frac{\ind_{\chi_u=\chi_l}}V
      \int_\epsilon^1\exp(2\pi i(k_u-k_l)v)\frac{\dd v}v
              +O_{D,\epsilon}(L^4Y^{-\epsilon/2}) .
\]
The product character is principal exactly when the
primitive characters agree. At fixed $D$ the error absorbs
any fixed power of $L$ since $K\to\infty$, so row summation
is allowed on the retained modes. In each character block
replace $1/v$ by $1/\epsilon$ in the integral of the
squared modulus and enlarge to $[0,1]$. The frequencies
there are distinct integers.
\end{proof}

Choose a smooth $w$ between zero and one, supported on
$[-\eta,1+\eta]$, agreeing with $\ind_{[0,1)}$ except
within distance $\eta$ of the endpoints. Replace the
indicator in \eqref{eq:highmark} by $w(s-v_q-j)$.
The error is $O_{\epsilon,J}(\sqrt\eta)+o(1)$ uniformly in
$n,a,D'$ even before expectation. Indeed the affected
prime set in each cell has mass $O_\epsilon(\eta)+o(1)$
under $1/(qV)$ by Mertens uniformly on subintervals,
and the remaining sum of modes has bounded second moment
by \eqref{eq:bessel} and \eqref{eq:parseval}. This use
of Bessel is the reason for the width of our original cells.

\subsection{Selection by the intermediate divisors}

Write $w(x)=\int_\R\widehat w(t)\exp(2\pi i tx)\dd t$.
With $\tau_u(t)=2\pi(k_u+t)/U$ set
\begin{align*}
     B_u(t)&=\frac1V\sum_{q\in\cQ}
                \frac{\omega(q)\ov{\chi_u(q)}q^{-i\tau_u(t)}}q,\\
     C_u(t)&=\prod_{z<p\le Y}
         \frac{1-1/p}{1-\omega(p)\ov{\chi_u(p)}p^{-i\tau_u(t)}/p}.
\end{align*}
Inverting the smooth cutoff and averaging
the independent valuations gives
\begin{equation}\label{eq:inv}
 \omega(a)\int_\R\widehat w(t)
    \sum_{|j|\le J}e^{-2\pi itj}\sum_u
     c_{uj}\chi_u(n/a)\left(\frac n{aX}\right)^{i\tau_u(t)}
                      B_u(t)C_u(t)\dd t .
\end{equation}
Here $B_u(t)$ comes from the marked prime, $C_u(t)$ from
all the independent factors after removing that prime once.
By duality in Lemma~\ref{lem:bessel}, testing the prime
vectors against the phase $\omega(q)\exp(-2\pi it v_q)$,
we have uniformly in $t$,
\begin{equation}\label{eq:summable}
     \sum_u|B_u(t)|^2\ll_\epsilon1,\qquad
                  \sum_u |c_{uj} B_u(t)|\ll_\epsilon1 .
\end{equation}
Consequently one may cut the integral to $|t|\le T_0$
at cost $O_{\epsilon,J}(\int_{|t|>T_0}|\widehat w(t)|\dd t)$.
Moreover
\[
             |C_u(t)|\le\exp(-d(\chi_u,\tau_u(t))^2+O(1/z)).
\]
All terms with $d^2>\xi$ now cost $o(1)$ in total, even
when $\xi$ grows arbitrarily slowly.

In the second case of Section~\ref{sec:separation} there are eventually no
pairs in the band test up to height $X^{D+1}$ for this
fixed $D$. Then nothing remains.
In the first case compare a surviving mode with
$(\chi_*,t_*)$. On $z<p\le Y$ the squared distance
between the two twists is at most $4\xi$ by the triangle
inequality. On restricting to $L^{30}<p\le Y$ we find,
by \eqref{eq:pnt}, a lower bound
\begin{equation}\label{eq:separate}
      \log(K/30)-\ind_{\chi_u=\chi_*}
             \int_{30R}^U\cos((\tau_u(t)-t_*)v)\frac{\dd v}v+o(1).
\end{equation}
Since $4\xi=o(\log K)$ we must have $\chi_u=\chi_*$.
Split the integral at the reciprocal of the absolute
frequency difference and integrate by parts above it.
This gives
\begin{equation}\label{eq:close}
                  |\tau_u(t)-t_*|U\le \exp(4\xi+O(1))=K^{o(1)} .
\end{equation}
In \eqref{eq:inv} replace the power of $n/(aX)$ by the
one of height $t_*$. By \eqref{eq:summable} and
\eqref{eq:close}, the mean absolute error is
$O_{\epsilon,J,w,C}(K^{-1+o(1)})$ since
$|\log(n/X)|\ll_C R$ and the mean of $\log a$ is $O(R)$.
Using the power of $n$ itself in this step would have
introduced a loss of order $L/R$.

All selection conditions in \eqref{eq:inv} are independent
of $n$. We have obtained a scalar $b_X$ times $H_*(n)$,
with the same scalar at every base. It contains $X^{-it_*}$
in the first case and is zero in the second. For any
$\rho>0$ choose $\epsilon$ small, $J$ large, $\eta$ small
and then $T_0$ large, in that order, to get
\begin{equation}\label{eq:scalarapprox}
  \limsup_X\sup_{|\log(Z/X)|\le CR}
    \frac1Z\sum_{Z\le n<2Z}|M_0(n)-b_X H_*(n)|\le\rho .
\end{equation}
For $\rho\le1$ the scalars are bounded independently of
$\rho$ by \eqref{eq:Dmoment} and $|H_*|=1$.

\subsection{Identifying the scalar}

\begin{proof}[Conclusion of Proposition~\ref{prop:subtract}]
Fix the complexity, the base range and $\epsilon_0>0$.
Take $D$ sufficiently large as in Proposition~\ref{prop:r},
also with $D>D_0+2$ if the reference pair exists. We keep
it fixed throughout the limit in $X$.
In the first case
\[
           \frac1X\sum_{n\le X}(F-G)(n)\ov{H_*(n)}=o(1).
\]
To see this, fix $S_Y(n)=d$ as in the proof of
\eqref{eq:twist}. At $n=de$, $\ov{H_*(de)}$ is a
constant depending on $d$ of modulus one times
$\ov{\chi_*(e)}\exp(-it_*\log e)$, so \eqref{eq:roughcoeff}
applies. For the part involving $G$ use Lemma~\ref{lem:sample}
at a single shift with test $G\ov{H_*}$, followed by
\eqref{eq:scalarapprox} on dyadic subintervals of the prefix.
It suffices to keep $n>2^{-j}X$ for fixed $j$. The rest
of the true sum with $G$ costs $O(2^{-j})$ by
Lemma~\ref{lem:marked}, uniformly down to base one.
Thus $\limsup_X |m_*-b_X|\ll\rho$ upon letting $j\to\infty$.
In the second case these scalars are already both zero.
Since $\rho$ is arbitrary, \eqref{eq:conditional} follows
with $b_X=m_*$. Apply the block argument of
Section~\ref{sec:sampling} to $G-m_* H_*$. Its contribution
tends to zero at this fixed $D$, even for the original test
class rather than a finite net. Proposition~\ref{prop:r}
bounds the remaining limit superior by $\epsilon_0$.
The expression in \eqref{eq:nil} is independent of the
projection. Letting $\epsilon_0$ tend to zero proves the
claim.
\end{proof}

\section{Replacing a factor in a product}\label{sec:transfer}

The projection is no longer present in the assertions we use
on several forms. We first explain which facts allow a
one-dimensional local estimate to be used in the presence
of unrelated weights.

\subsection{Two transfer principles}

A disk-valued array $D_X$ has a dilation rule if there are
completely multiplicative phases $\omega_X$ such that
\begin{equation}\label{eq:dil}
        \frac1X\sum_{n\le CX}|D_X(dn)-\omega_X(d)D_X(n)|=o(1)
\end{equation}
for every fixed $C>0$ and fixed positive integer $d$.
We say that the rule is eventually exact if the identity
holds for all $n$ once $X$ is sufficiently large for $d$.
The distinct shift condition is
\begin{equation}\label{eq:shifts}
        \frac1X\sum_{n\le CX}
          \prod_{i=1}^b\conj^{\epsilon_i}D_X(n+u_i)=o(1)
\end{equation}
for all fixed $C>0$, $b\ge1$, distinct fixed integer
shifts and choices of conjugation.

First, for a disk-valued array with an eventually exact
rule, the local conclusion \eqref{eq:nil} at every fixed
complexity on the stated moving bases gives
\eqref{eq:shifts}, also with fixed residue restrictions.
This is the implication in \cite[Section 11]{E}, with
the scope verified in \cite[Section 15.1]{Erase}.
Here are the relevant hypotheses. In that argument the
extension to positive reduced rationals uses
$D_X(a/b)=D_X(a)\ov{\omega_X(b)}$. For fixed $d$ its
dilation identity on rationals follows eventually from
the integer identities for divisors of $d$. In a limiting
harmonic law the dilations therefore give the exact
slice identities \cite[(11.1)--(11.2)]{E}. The exterior
conditional means and their common observation in
Lemmas 11.1--11.2 there use those identities and the
disk bound. For Lemma 11.3 there, the input at increasing
block lengths must be uniform in the time location in
the limiting law. For each fixed block and location
$B>0$ one may choose an approximating scale $X$ so
late that $|\log B|\le R$ and the block is shorter than
the required fixed multiple of $BX$. The maximum on a
fixed block is uniformly Lipschitz in the letters and
the time endpoints have zero mass. Thus failure of that
uniformity would contradict \eqref{eq:nil} on a diagonal,
using a bounded dyadic cover. This is the only analytic
input to the weighted estimate and prime averaging of
\cite[Sections 11.3--11.5]{E}. Neither the original
long range of exact dilations nor its twisted mean
hypothesis is used again. Cover compact time intervals
and discard a short prefix to get \eqref{eq:shifts}.

Second, in an ordinary sum with one distinguished factor
satisfying \eqref{eq:dil} and \eqref{eq:shifts} one has
cancellation in the presence of any fixed number of other
factors with dilation rules, at forms nonproportional
to the distinguished one. For eventually exact rules this
is \cite[Proposition 2.2]{E}. In the general case use
\cite[Proposition 3.1]{B}. Indeed change to the distinguished
argument $m=L_0(n)$ using its residue class. Each other
argument is a positive rational multiple of $m$ plus a
nonzero constant on this class, hence a floor with bounded
periodic integer correction. The exceptional small arguments
can be omitted by the weight. The resulting finite-alphabet
periodic weights are admissible, and varying coefficients
can be treated one class at a time. Intervals follow by
differences of prefixes and approximation of endpoints.
This second implication is unconditional.

\subsection{A local version of the second principle}

If $V_X$ is a product on the forms with one such distinguished
factor and all other factors obeying dilation rules, then
\begin{equation}\label{eq:separated}
      \frac1X\sum_{n\in J_X}
                  \prod_{i=1}^b \conj^{\epsilon_i}V_X(n+u_i)=o(1)
\end{equation}
whenever the fixed shifts have mutual distances greater than
$D_0=\max_{i,j}|\beta_i-\beta_j|$. Indeed distinguish one
occurrence of that factor. Its form is nonproportional to
all the others by the separation. One may include a fixed
period in $V_X$.

For clarity, \eqref{eq:separated} implies
$\cN_{s,H}(V_X)=o(1)$ at all fixed orders. Upon division by
a constant assume $|V_X|\le1$. At a fixed length $b$ first
average the $2^s$-th powers of the block norms over the starts
in $J_X$. The proportion of cubes having two vertices within
$D_0$ is $O_{s,D_0}(1/b)$ since each forbidden difference
is a nonzero linear form in the steps. The other cubes
give $o_X(1)$ by \eqref{eq:separated}. To pass to longer
intervals use \cite[(6.7)]{E}, with $I_t=t+[0,b)\cap\Z$,
\begin{equation}\label{eq:paving}
        \|V_X\|_{U^s(J)}^{2^s}\ll_s
          \frac1{|J|}\sum_{I_t\subset J}\|V_X\|_{U^s(I_t)}
                                   +\frac b{|J|}.
\end{equation}
This follows by partition into blocks, Gowers--Cauchy--Schwarz
on the pieces and averaging offsets. For each assignment
of the blocks of the base and its $s$ neighbors there are
$O_s(1)$ possible assignments at all other vertices. The
sum over each assignment is bounded by $O_s(b^{s+1})$
times the norm at the base block. Cubes touching the ends
cost $O_s(b|J|^s)$ before normalization. In
\eqref{eq:paving} the first term is bounded by a constant
times the centered discrete maximal function of the block
norms at $x$ when $J\in\cJ_H(x)$. Use its $\ell^2$ bound,
then let $b$ tend to infinity.

The same conclusion holds for the average over $x$ of
the maximal absolute normalized correlations on these $J$
against words in any fixed family closed under contiguous
subwords with supremum norm covering numbers
$\log N_\eta(b)=o_\eta(b)$ at each fixed accuracy.
This is the other implication of \cite[proof of Theorem 6.2]{E}
from (6.5) there. On each class modulo an integer $>D_0$,
represent the real and imaginary parts of the weighted
letters separately as conditional means of independent
sign draws. Their joint law at fixed block length converges
to the uniform sign law by \eqref{eq:separated}. Jensen
and the exponential moment bound, summed over an $\eta$-net,
give a mean maximum
$O(\eta+\sqrt{(1+D_0)\log(4N_\eta(b))/b})$ in the limit.
For the passage to longer intervals use the triangle
inequality on subwords and the same maximal bound.

\subsection{The replacement theorem}

\begin{thm}\label{thm:replace}
At a fast site of \eqref{eq:product}, take the parameters
of \eqref{eq:params}. Suppose $\chi$ is primitive of
conductor $\le z$, $|t|\le X^{D_0'}$ for a fixed $D_0'$ and
\begin{equation}\label{eq:choose}
           \sum_{z<p\le Y}\frac{1-\Re(f(p)\ov{\chi(p)}p^{-it})}p
                                                          \le \xi/2 .
\end{equation}
Replace the factor there by $m_z H_z$ as in
\eqref{eq:model}--\eqref{eq:scalar}, using the original $y$.
For the change $V_X$ in $A$ one has
$\cN_{s,H}(V_X)=o(1)$ at every fixed order, and the same
holds for the word tests just specified. The other thresholds
need only tend to infinity. For a completely multiplicative
phase at the distinguished site one may use $\xi$ in
\eqref{eq:choose}, and in the second case of
Section~\ref{sec:separation} one may replace that factor
by zero.
\end{thm}

\begin{proof}
For phases at all sites, $(F-m_*H_*)/2$ at the distinguished
one has modulus at most one and an eventually exact rule.
Indeed $F$ and the nonzero model have the same dilation
at every prime up to $z$. Use Proposition~\ref{prop:subtract}
and the two transfer principles. All the neighbors have
eventually exact rules since their thresholds diverge.
This proves \eqref{eq:separated} and the theorem for phases.

For general multiplicative functions it suffices to prove
\eqref{eq:separated}. Fix a large $W_0$ and record the
values on prime powers up to the prime cutoff $W_0$ in
the periodic factor, capping valuations at a large fixed
integer $J_0$. These factors are common to the two terms
at the distinguished site. Above $W_0$ and up to each
threshold draw independent phases of mean $f_j(p)$ and
extend completely multiplicatively with values one at all
other primes. Use independent draws for different occurrences
in \eqref{eq:separated}. For each fixed number of occurrences
the original products are recovered in expectation with
mean absolute error
\begin{equation}\label{eq:random}
                   O(1/W_0)+O_{W_0}(2^{-J_0})+o_X(1).
\end{equation}
Indeed squares of primes above $W_0$ and high valuations
at smaller primes are the only exceptions, by counting
multiples on a prefix containing all arguments and using
injectivity. For the model, draws entering $m_z$ are above
$z$ and independent of those entering $H_z$. Their expected
scalar differs from the prescribed one by $O(1/z)$ from
the squares on the scalar's own prefix.

For the designated site the left side of \eqref{eq:choose}
with the drawn phases has expectation at most $\xi/2$ and
variance $O(1/z)$. It is therefore at most $\xi$ except
with probability $o(1)$. The phase result applies uniformly
on the retained draws, since failure would select a sequence
of failures of the preceding argument. When one occurrence
is distinguished the other differences can be expanded
or kept as bounded arrays with their own rules. Let $X$,
$J_0$, then $W_0$ tend to infinity in \eqref{eq:random}.
This proves \eqref{eq:separated} for the difference and
hence both conclusions.
\end{proof}

The theorem can be applied successively. Each $H_z$ is
multiplicative and can be written with threshold $X$ by
using itself as the weight above $X$. Scalars of modulus
at most one may be kept outside. Taking the whole dyadic
interval in the local maximum gives the corresponding
global estimates.

\section{What the fast sites determine}\label{sec:formulas}

\subsection{Models with prescribed parameters}

\begin{proof}[Proof of Corollary~\ref{cor:profile}]
At every site \eqref{eq:choose} holds eventually, because
$\xi\to\infty$. Theorem~\ref{thm:replace} and telescoping
give $\cN_{s,H}(A-A_0)=o(1)$. To evaluate the model, apply
\cite[Theorem 7.2]{E} to its multiplicative functions
$H_{j,z_j}$ with threshold $X$, the same functions as weights
above $X$ and exponent $\alpha=1$ there. Their distances to
the given twists up to $X$ are bounded. Above $z_j$ the
functions at primes already agree with the twists.
The internal cutoff of that theorem is
$z'=\exp(L^{1/3})\ge z_j$. Its model therefore has the same
profinite factors $P_{j,z_j}$ and scalar $\lfloor X\rfloor/X$
at each site. The allowed fixed boxes there cover our heights.
Multiply by the original scalars and use the triangle
inequality and Lipschitz continuity of $v^{2^s}$ on $[0,1]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}]
Vandermonde inversion gives polynomial heights. Replace all
fast sites except the designated one by the same procedure.
In the resulting product omit the extracted scalars for the
moment. Use \cite[Theorem 8.1]{E} at the designated site,
absorbing $h_{j_0}$ into $B_{j_0}$. The other sites now have
threshold $X$ and their distances up to $X$ are bounded as
in the proof just given. Both moment and distance hypotheses
of that theorem hold. Its cutoff at the designated site
is exactly $\exp((\log y_{j_0})^{1/3})$. If none was designated,
use \cite[Theorems 4.1 and 6.2]{E} on all the replaced sites
with threshold $X$. This proves both formulas after restoring
the constants. The errors in the interval sums are covered
by the word assertion of Theorem~\ref{thm:replace} on the
whole interval, using interval indicators.
\end{proof}

\subsection{Finding parameters at a fast site}

We need a converse use of the analytic estimates, in the
presence of as many slow sites as desired.

\begin{lem}\label{lem:fast}
Suppose \eqref{eq:big} or $\cN_{s,H}(A)\gg1$ holds.
After extraction, at every fast site there is a pair of
bounded conductor and height bounded by a fixed power of
$X$ such that
\begin{equation}\label{eq:fastpair}
         \cD(f,\chi n^{it};y)^2\ll1,\qquad |m_z|\gg1,\qquad z=L^{1/4}.
\end{equation}
Every choice of such polynomially bounded pairs with bounded
conductors and distances at the fast sites has the scalar
lower bound. No relation among their heights is assumed.
\end{lem}

\begin{proof}
First suppose all the thresholds are fast, the functions
are completely multiplicative phases and we have a large
interval sum. Extract the alternatives of
Section~\ref{sec:separation} simultaneously. The second
alternative at any site gives cancellation by
Theorem~\ref{thm:replace}. In the first, replace all sites
by their models at the selected pairs $(\chi_j,t_j)$.
Every scalar has modulus bounded below, and the product
of the models without the scalars has a large sum.
Apply \cite[Theorem 1.1]{E} to this product with all thresholds
equal to $X$. We obtain pairs $(\chi'_j,t'_j)$ of bounded
conductor, with polynomial heights and bounded distances
up to $X$ to the $H_{j,z}$.

Above $L^{30}$ the two twists at any site are therefore
at bounded distance from each other up to $X$.
As in \eqref{eq:separate}, now with upper log endpoint
$L$, distinct primitive characters would give squared
distance $\log(L/(30R))+o(1)$. For identical characters
the distance squared is at least
\[
       \min\{\log^+(|t'_j-t_j|L),\log(L/(30R))\}-O(1),
\]
where $\log^+0=0$. Hence $\chi_j=\chi'_j$ and
$|t'_j-t_j|L=O(1)$. This change of height costs $O(1)$
in distance by summing $(\log p)^2/p$. It follows that
the initially selected pair has bounded distance to $f_j$
up to $z$. We have also recovered the bounded conductor.

To reach the original cutoff $y$ use the large scalar,
as in \cite[Section 5.2]{E}. Temporarily suppress the
site index. The mean of
\[
          G(n)=\ind_{S_y(n)=n}\,f(v(n))\ov{\chi(v(n))}v(n)^{-it}
\]
up to $X/d$ has modulus bounded below for at least one
rough $d$ with $y^c\le X/d\le y^{C_1}$, at suitable fixed
$c>0,C_1<\infty$. Indeed \eqref{eq:ends} bounds both discarded
tails and the reciprocal mass of the retained terms in
\eqref{eq:margin}. By Hal\'asz's theorem in the form
\cite[Corollary 1]{GS}, with a sufficiently large fixed
height bound, there is $\tau=O(1)$ such that
$\cD(G,n^{i\tau};X/d)^2\ll1$. Passing to $y$ costs at most
$O_c(1)$ by Mertens. Up to $z$ this $G$ has prime values
one. Multiply by the small prime part of
$f\ov\Theta\,n^{-it}$, whose distance from one is bounded
by the previous paragraph. Thus
$\cD(f,\chi n^{i(t+\tau)};y)^2\ll1$ since the conductor is
bounded. This proves existence of the required kind of
pair for the original functions in this first case.
For the scalar at a newly chosen pair one must invoke
Theorem~\ref{thm:replace} again. A bounded change of height
alone would not control that scalar.

Next allow arbitrary neighbors with eventually exact dilation
rules, still with a phase at the chosen fast site.
If no fixed conductor and polynomial height bounds give
bounded distance along a subsequence, the array at that
site must satisfy \eqref{eq:shifts}. Indeed a failure
provides a large sum of a product of translates of that
one array and its conjugate, at distinct fixed shifts.
Discard a small prefix and split into finitely many
intervals in dyadic ranges comparable to $X$.
All thresholds in that problem are fast. If a threshold
exceeds the new base, lower it to the base, absorbing
the excess into the weight. The reciprocal mass lost is
bounded, and the new heights are still polynomial in $X$.
The case just proved supplies a pair at one occurrence,
conjugating it if necessary, a contradiction.
The sampling principle in Section~\ref{sec:transfer} now
contradicts the large interval sum. This gives the required
pairs at all fast sites by successive extraction.

We describe the step to general multiplicative functions.
In either hypothesis of the lemma we have
$X^{-1}\sum_{J_X}|A|\gg1$. In the local case each cube
power is bounded by a constant times the interval average
of $|A|$, by retaining one vertex, and the discrete
maximal inequality in $\ell^2$ suffices. In particular
\begin{equation}\label{eq:loss}
        \sum_{p\le y_j}\frac{1-|f_j(p)|}p
                 +\sum_{y_j<p\le X}\frac{1-h_j(p)}p\ll1
                                  \quad(1\le j\le k).
\end{equation}
In fact the nonnegative multiplicative function
$F_1=(|f_j|\circ S_{y_j})(h_j\circ R_{y_j})$ has a large
mean on a prefix of length $C_2X$, $C_2\ge1$ fixed,
by injectivity. Put $c_p=1-F_1(p)$ and
$Z(n)=\sum_{p\le X^{1/4}}c_p\ind_{p\parallel n}$.
Its mean is $\mu+o(1)$ and the mean of $(Z-\mu)^2$
is at most $\mu+o(1)$, where
$\mu=\sum_{p\le X^{1/4}}c_p(1/p-1/p^2)$.
Count each $p\parallel n$ by a difference of two
indicators and use $O(X^{1/2})$ pairs. Since
$F_1(n)\le\exp(-Z(n))$, Chebyshev gives $\mu=O(1)$.
The remaining reciprocal mass is bounded.

For a large interval sum take the phase draws of
\eqref{eq:random}, first choosing $W_0,J_0$ sufficiently
large. A proportion bounded below of the draws retain
a large sum. The expected squared distances of the drawn
phases from the $f_j$ up to their own thresholds are bounded,
since the expected loss at $p>W_0$ is $1-|f_j(p)|^2$.
By Markov one can retain a draw with a large sum and all
these distances bounded. The result for phases and the
triangle inequality give the required pairs for the
original $f_j$. For disk values the triangle inequality
follows at each prime by realizing the values as expectations
of independent unit phases and taking the $L^2$ triangle
inequality, then summing in the weighted Euclidean norm.

For the local hypothesis apply \eqref{eq:paving} with a
fixed sufficiently large length. The average of those
fixed-block norms is bounded below uniformly as the fixed
length grows, by the maximal inequality. The same holds for
their $2^s$-th powers by Jensen. Choose the length so that
the cubes with two vertices within $D_0$ cannot account for
this. Some fixed cube with all vertices separated therefore
gives a large ordinary sum upon averaging over its translates
in $J_X$ and passing to a subsequence. The forms at these
vertices are pairwise nonproportional. Apply the interval
case just proved to the enlarged list and retain the pairs
at the base vertex.

Finally for \emph{any} choices as in the last sentence of
the lemma, \eqref{eq:choose} holds eventually at every fast
site. Replacing those sites by Theorem~\ref{thm:replace}
preserves the lower bound up to $o(1)$. The product of the
moduli of their scalars must thus be bounded below. This
proves \eqref{eq:fastpair}.
\end{proof}

\subsection{Leaving only powers and fixed residue data}

There is a further simplification when several slow sites
remain. Even after a fast replacement, the factor $P_z$
depends on primes up to $L^{1/4}$. Freezing all these primes
in a periodic weight would give a growing period.

\begin{lem}\label{lem:tail}
At a replaced site with bounded conductor and polynomial
height put $g_0(n)=f(n)\ov{\Theta(n)}n^{-it}$,
$T_W(n)=g_0(S_z(n)/S_W(n))$ and
$a_W=\int_{\bZ}T_W$. Then the change
\begin{equation}\label{eq:tail}
                   H_z(n)\ \longmapsto\ a_W H_W(n)
\end{equation}
in the product has error tending to zero in $\cN_{s,H}$
as $X\to\infty$ and then $W\to\infty$.
The same is true of the maximal interval sums divided by $X$.
Here $W$ contains all primes of the conductor. Neighbors
may be any of the readings in \eqref{eq:reading} at
divergent thresholds, or arrays with dilation rules.
The lemma is unconditional.
\end{lem}

\begin{proof}
It suffices to treat a diagonal $W=W_X\to\infty$, $W\le z$.
The difference is $H_W(T_W-a_W)$. First let $f$ on the
primes up to $W$ be a completely multiplicative phase.
The half-difference has an eventually exact dilation
rule. We verify \eqref{eq:shifts} directly.

In each fixed product at distinct shifts, separate the
common real phase from the finite prime data. The calculation
in \cite[Sections 4.2--4.3]{E} uses only polynomial heights
and divisor truncation. Here is a direct verification in
this smaller range. Expand the values of $S_z$ by the
divisors and exclusion sums in the proof of
Lemma~\ref{lem:sample}, keeping the classes of the unit
parts for the conductor. Those are read modulo the
specified smooth parts times the conductor. The same
tail argument leaves $X^{o(1)}$ classes and tuples.
On each progression use Lemma~\ref{lem:osc}. In the large
range the integral as well as the sum has a power saving
for $B_*>X^{1/4}$. For the integral one can use the finite
partition by derivative orders in that proof and the
integral derivative test at orders at least two. In the
other range use the variation bound. Thus on any interval
in $[cX,CX]$, $c>0$, the normalized sum equals the normalized
real integral times the joint Haar mean up to $o(1)$.
Small prefixes can be discarded.

In this mean the prime data up to $W$ are independent of
all the $T_W$. At larger primes the shifted points have
distinct roots modulo $p$ eventually. As in
Lemma~\ref{lem:sample}, the law of the $T_W$ at those shifts
has total variation distance $O_b(1/W)$ from the product
of its marginal laws. Under that product law every factor
$T_W-a_W$ is centered. The real integral is common to the
whole product, so this proves \eqref{eq:shifts}.
Apply the transfer principles of Section~\ref{sec:transfer}.

For general $f$ isolate primes up to $W_0$ in the periodic
weight as before and draw phases only on $W_0<p\le W$.
Keep the entire $T_W$ and its mean unchanged. The small
prime part of $H_W$ is restored in expectation off the
exceptions of \eqref{eq:random}. The same argument at any
neighbors requiring it proves \eqref{eq:separated}, and
hence both conclusions. Failure in the stated iterated
limit would give a failing diagonal, which proves the lemma.
\end{proof}

Choose $W$ large fixed to preserve a positive lower bound,
then cap the valuations up to $W$ at a second large fixed
integer. The resulting factors $P_W$ are periodic with
bounded period, and the cost is arbitrarily small in
mean absolute value, hence also in the averaged local
norms by the maximal bound. Thus a large sum or averaged
norm leaves the fast heights from Lemma~\ref{lem:fast}
as explicit powers, times a fixed-period weight and the
remaining slow factors.

\section{One dilation for all the vertices}\label{sec:dilations}

We now prove the analytic restriction on the heights at
the explicit sites. This part is unconditional. The prime
in the argument dilates the \emph{whole cube}. Its subsequent
replacement by an integer variable will let us take a single
difference per unspecified site regardless of the order of
the cube.

\begin{prop}[Elimination of unspecified sites]\label{prop:eliminate}
Partition the forms in \eqref{eq:forms} into a set $I$
of $r\ge1$ explicit sites and a set $S$ of $l\ge0$ other sites.
Consider
\[
          V(n)=\psi(n)\prod_{i\in S}F_i(L_i(n))
                                \prod_{j\in I}L_j(n)^{it_j},
                         \qquad |t_j|\le X^D ,
\]
where $D$ is fixed and the $F_i$ satisfy \eqref{eq:dil}
or are of the form \eqref{eq:reading} with $y_i\to\infty$.
Put $D_S(T)=\prod_{i\in S}(T-\beta_i)$. If $\cN_{s,H}(V)\gg1$,
then
\begin{equation}\label{eq:annihilator}
       B_S:=\max_{0\le a<r}X^{-l-a}
           \left|\sum_{j\in I}t_j D_S(\beta_j)\beta_j^a\right|
                                                        \ll Q^s .
\end{equation}
We also use $s=0$ to denote the hypothesis of a sum of
modulus $\gg X$ on a subinterval of $J_X$, with conclusion
$B_S\ll1$.
\end{prop}

\subsection{Finding a useful cube length}

Suppose to the contrary that $B_S/Q^s\to\infty$.
The randomization in \eqref{eq:random} lets us assume
\eqref{eq:dil} at all sites of $S$. The exceptional mean
absolute error can be made arbitrarily small, so its
$\cN_{s,H}$ is small by the maximal inequality as before.
Use convexity to retain a realization with a positive
lower bound. This leaves all explicit heights unchanged.

Next multiply each argument by $A_2/a_j$, where $A_2$
is a common multiple of the slopes, and change the variable
to $A_2 n$. The errors for these fixed multipliers are small
in mean by injectivity and \eqref{eq:dil}. Absorb constant
phases and the condition of divisibility by $A_2$ into the
periodic weight. This preserves a lower bound in the local
hypothesis. Indeed map $[a,b]\cap\Z$ to
$[A_2a,A_2b]\cap\Z$. All cubes giving a nonzero product
have base and steps divisible by $A_2$ and the normalization
changes by a bounded factor. In the average over starts
retain just those divisible by $A_2$. Take a comparable
minimum length, for example $\max(1,A_2(H-1))$, and increase
the fixed proximity constant if needed.
Renaming parameters, the arguments are now $n+h_j$ with
distinct integer $h_j=A_2\beta_j$. The normalized quantities
in \eqref{eq:annihilator} change by fixed factors.

For $s\ge1$ set
\[
     h=\left\lfloor\max\{\sqrt H,\ H(B_S/Q^s)^{-1/(2s)}\}\right\rfloor .
\]
Then $h\to\infty$, $h=o(H)$, $h=o(X)$ and
$B_S(h/X)^s\to\infty$. By \eqref{eq:paving} and the maximal
inequality the average of the $2^s$-th powers of the norms
on blocks of length $h$ is bounded below. For $s=0$ put
$h=1$ and use the interval sum directly.

\subsection{The common observation}

We state the input used at the sites of $S$. On a subsequence
there are arrays $M_i$ with \eqref{eq:dil}, with the same
phases as $F_i$, such that $(F_i-M_i)/2$ satisfies
\eqref{eq:shifts}. There are arbitrarily large integers
$P$ and disk-valued arrays $C_{i,P}$, all realized along
the same subsequence, such that with $p$ uniform on the
primes of $[P,2P)$,
\begin{equation}\label{eq:recover}
      \lim_{P\to\infty}\limsup_{X\to\infty}
         \E_p\sum_{i\in S}\sum_{X/4\le n\le 5X}
             \frac{|C_{i,P}(pn)-\omega_i(p) M_i(n)|^2}n=0 .
\end{equation}
For each $i$ the words of $C_{i,P}$ of length $P$ can be
read from a deterministic list of log cardinality
$o(P/\log P)$ with mean error tending to zero for each
fixed $P$ as $X\to\infty$. The error is distance in
supremum norm to the nearest word on the list, averaged
over any integer interval in $[cX,CX]$ of length comparable
to $X$, with $c,C$ fixed for that $P$.

This is the common recovery input of
\cite[Lemmas 3.1 and 3.2]{P} in the form of
\cite[Section 4, in particular (4.7)]{B}. We recall the
passage to the stated arrays to clarify the order of limits.
Take a joint harmonic limit of the time $n/X$, the profinite
integer and all the letters at rational shifts, after extending
by the rule of Section~\ref{sec:transfer} and extracting the
phases at fixed integers. Mean errors in \eqref{eq:dil}
vanish on compact windows, so the dilation identities hold
in the limit. Each $M_i$ is the conditional mean of a letter
given time, residues and all letters at the other indices.
These means have the same dilation rule and are measurable
using the letters outside any prescribed finite set together
with the base. Conditioning at one distinct shift gives
\eqref{eq:shifts} for the half-difference. The recovery
in \cite[(4.7)]{B} with width at least four gives
\eqref{eq:recover} by restriction to the first band, of
positive relative density. Approximate the countable
family of means and observations by bounded continuous
cylinder functions in local $L^2$ and let their accuracy
increase on a diagonal. The joint limits include all fixed
readings at $dn+v$, since their squared errors are controlled
by $d$ times the errors on enlarged windows. The distance
to a fixed finite word list is continuous and vanishes in
the limiting law. These are the realization and projection
arguments of \cite[Sections 4.3--4.4]{B}. If $S$ is empty
we may take any $P\to\infty$.

Replace all $F_i$ by $M_i$ \emph{before} expanding the
averaged norms. Each difference satisfies the transfer
conditions in Section~\ref{sec:transfer} with the other
factors, including the explicit powers. The change in the
average of powers on length $h$ blocks is $o(1)$ for
$s\ge1$, by fixed cubes and \eqref{eq:paving}. The same
holds for normalized interval sums for $s=0$.
Write $V_0$ for the resulting product.

Now expand. For $\mathbf v\in\R^s$ put
$W(\mathbf v)=(1-\sum_{\ell=1}^s|v_\ell|)_+$.
With a fixed continuous $a$ of modulus at most one,
compactly supported in $(1,2)$, we have
\begin{equation}\label{eq:cubelower}
   \left|\frac1{Xh^s}\sum_{n,\mathbf d}
       a(n/X) W(\mathbf d/h)\prod_{\epsilon\in\{0,1\}^s}
             \conj^{|\epsilon|}V_0(n+\epsilon\cdot\mathbf d)\right|
                                                          \gg1 .
\end{equation}
Indeed $hW(\mathbf d/h)$ counts the starts of a block
containing all vertices for an interior base. The edge
error is $O_s(h/X)$ after normalization, and there are
$\asymp_s h^{s+1}$ cubes on a block. Approximate the time
interval by a continuous weight in mean at fixed accuracy,
extracting limits of endpoints if necessary. For $s=0$
the products contain a single vertex and $W=1$.

\subsection{Freeing the residue of each step}

For a fixed selected $P$ use the independent integer variables
\begin{align*}
 & x\in[PX/2,6PX],\qquad
        \mathbf y\in[-3Ph,3Ph]^s,\\
 & v\in[0,P),\qquad\mathbf w\in[0,P)^s .
\end{align*}
Use uniform probability on these boxes. For $p$ as in
\eqref{eq:recover}, $p\nmid M$, put
\begin{align*}
       b_\epsilon&=x+v+\epsilon\cdot(\mathbf y+\mathbf w),\\
       U_\epsilon&=\psi(p^{-1} b_\epsilon)
                \prod_{i\in S} C_{i,P}(b_\epsilon+p h_i)
                \prod_{j\in I}(b_\epsilon+p h_j)^{it_j},\\
       D_p&=a(x/(pX))W(\mathbf y/(ph))
                \prod_\epsilon\conj^{|\epsilon|} U_\epsilon ,
\end{align*}
with inverse modulo $M$. All arguments are positive for
large $X$ at fixed $P$. Define $K_p(n)=p\ind_{p\mid n}$.
Inserting
\begin{equation}\label{eq:kmark}
                   K_p(x+v)\prod_{\ell=1}^s K_p(y_\ell+w_\ell)
\end{equation}
in the average of $D_p$ permits the substitution
$x=pn-v$, $\mathbf y=p\mathbf d-\mathbf w$.
The boxes cover the support in \eqref{eq:cubelower}.
The time and step cutoffs change by $o_X(1)$ uniformly
at fixed $P$ since $h\to\infty$ when there are steps.
The factor from normalization is comparable to
$(p/P)^{s+1}$. The factors from dilation of the explicit
powers and of the $M_i$ are phases, which cancel over
the vertices when $s\ge1$.
The mean error in using \eqref{eq:recover} is $o(1)$
in the order $X$ then $P$, by Cauchy--Schwarz.
For each vertex and shift the argument before dilation
has marginal bounded by a constant times the uniform
measure on $[X/4,5X]$, since at given steps it is a
translate of the base. Thus the average over $p$ of
the modulus of the marked mean is bounded below.

We can remove \eqref{eq:kmark} in this assertion.
Here are the details for the additional step variables.
At fixed $x,\mathbf y$ record the words on the bounded
number of length $P$ blocks around each
$x+\epsilon\cdot\mathbf y$ needed to read all
$v,\mathbf w,p$. Their mean approximation cost tends
to zero at each fixed $P$, by first fixing the steps
and bounding the marginal over $x$ by the uniform
measure on a comparable enlarged interval.
For the explicit powers record rounded Taylor coefficients
at those centers to any fixed degree $d>D+1$.
For increments $O(P)$ the remainder is $O_{P,d}(X^{D-d-1})$.
At degree $b$ round modulo $2\pi$ to accuracy a small
fixed multiple of $P^{-b}$. This takes just $O(\log P)$
in log cardinality at fixed precision. Also record the
classes modulo $M$ and the times $x/(PX),\mathbf y/(Ph)$
to fixed precision. The total log cardinality is
$o(P/\log P)$.

For each fixed record, average over $v,\mathbf w$ the recorded
values times \eqref{eq:kmark} minus the same values without
the mark. Under independent uniform residues of $x,\mathbf y$
at the primes, these differences are centered and independent
as $p$ varies, conditionally on the fixed classes modulo $M$.
Each is bounded by $2^{s+1}+1$ since the mark has at most
one hit per coordinate. The residue law converges to the
uniform law in total variation at fixed $P$ by the Chinese
remainder theorem and divergence of each box length.
Insert deterministic aligning phases at the primes to measure
the mean absolute difference of the averages. Hoeffding's
inequality and the list size give $o(1)$ for the expected
maximum over the records. The actual choice of record can
thus depend on all residues. The bound on hits controls
the approximation errors too. Sending the fixed precision
to zero last and squaring by Jensen gives
\begin{equation}\label{eq:primeaverage}
        \liminf_{P\to\infty}\liminf_{X\to\infty}
          \E_p\left|\E_{x,\mathbf y,v,\mathbf w}D_p\right|^2>0 .
\end{equation}
All limits over $P$ here and below are along the selected
sequence.

\section{Eliminating a site at every vertex}\label{sec:differences}

\subsection{Replacing the prime by an integer}

Expand the square in \eqref{eq:primeaverage}, using independent
copies of all variables except $p$. For an integer $w_0$ larger
than the prime divisors of $M$ put
\[
     \Lambda_{w_0}(p)=
             \prod_{\substack{\ell<w_0\\\ell\ \mathrm{prime}}}
                       (1-1/\ell)^{-1}\ind_{\ell\nmid p}.
\]
In \eqref{eq:primeaverage} we may average over integers
$P\le p<2P$ with weight $\Lambda_{w_0}(p)$ and retain a
positive lower bound for some fixed $w_0$.

Here is the argument, following \cite[Section 4.2]{P}.
First convert the prime mean to an integer mean with von
Mangoldt weight $\Lambda$ by the prime number theorem and
$\log p=\log P+O(1)$. Higher prime powers give $o(1)$.
Set the periodic factor to zero for nonunits modulo $M$.
With $x,\mathbf y,x',\mathbf y'$ fixed, the single-variable
functions other than cutoffs and periodic weights are evaluated
on
\[
      v+\epsilon\cdot\mathbf w+p h_j,\qquad
                  v'+\epsilon\cdot\mathbf w'+p h_j .
\]
The offsets depending on the fixed variables go into the
functions. Expand the periodic factors in additive characters
of the individual variables modulo $M$. The remaining time
and step weights as functions of $p/P$ have a common modulus
of continuity. Approximate them by constants on a fixed
partition to any fixed accuracy. The limiting mean of either
nonnegative sieve weight is one for fixed $w_0$.

Embed the boxes of $p,v,v',\mathbf w,\mathbf w'$ in a prime
field of size between $C_1 P$ and $2C_1P$ with $C_1$
sufficiently large in terms of $s,k$ and the shifts.
Retain the coordinate cutoffs and extend functions by zero
outside the relevant ranges in centered representatives.
There is no wraparound on the boxes, and changes of
normalization cost bounded factors. Distinguish the factor
in $p$ containing the difference of the weights. Every
other linear form, including a coordinate for a cutoff,
has a kernel direction on which $p$ increases by one.
Average over a uniform translate in this direction,
discard the invariant bounded factor by Cauchy--Schwarz,
and expand the square. At the next application all previous
translates of the next factor remain invariant in its own
direction. Thus the average is bounded by the group Gowers
norm of the distinguished factor at any order
$d\ge 2^{s+1}k+2s+4$, using monotonicity on the group.
This argument needs no pointwise bound for the distinguished
factor.

For a piece of the partition, take a difference of two
prefixes in $p$. On cubes supported on a prefix the additive
character cancels since $d\ge2$ and all faces lift to
integer parallelograms. The group norm is bounded by
the corresponding interval norm by counting cubes.
Tao and Ter\"av\"ainen \cite[Theorem 1.4]{TTprime} give
\[
   \lim_{w_0\to\infty}\limsup_{T\to\infty}
               \|\Lambda-\Lambda_{w_0}\|_{U^d([1,T])}=0 .
\]
The estimates are uniform in the outer variables and $X$.
This proves the replacement by first choosing the accuracy,
then fixing $w_0$.

\subsection{One direction per site}

Use the same embedding, this time keeping the box indicators,
the fixed sieve, the periodic factors, the continuous weights
and the explicit powers in the distinguished factor.
For each $i\in S$ the direction
\[
                    e_i=(1,-h_i,-h_i,\mathbf 0,\mathbf 0)
\]
leaves unchanged the arguments at site $i$ in both copies
at \emph{all} vertices. Apply the preceding translation and
Cauchy--Schwarz argument $l$ times, keeping the outer variables
inside each Cauchy--Schwarz average. The $2^l$-th power of
the lower bound, up to a fixed factor, is bounded above
by the modulus of the average of the distinguished factor
over the cube of translates
\[
        (p,v,v',\mathbf w,\mathbf w')+\sum_{i\in E}u_i e_i,
                                      \qquad E\subset S ,
\]
with conjugations according to $|E|$. The $u_i$ are independent
uniform field elements. When $l=0$ this is the original
average with the fixed sieve. On the support of the cube
the centered representative of $u_i$ is the difference of
two adjacent first coordinates and has modulus $<P$.
Increasing $C_1$ at the outset ensures there is no wraparound
in any coordinate of a supported cube.

At fixed inner coordinates the phase involving $x$ is
\begin{equation}\label{eq:expansion}
    \sum_{j\in I}\sum_{E\subset S}\sum_{\epsilon}
      (-1)^{|E|+|\epsilon|} t_j
       \log\big(x+c_{j,E}+\epsilon\cdot(\mathbf y+\mathbf w)\big),
    \quad
    c_{j,E}=v+p h_j+\sum_{i\in E}(h_j-h_i)u_i .
\end{equation}
The remaining dependence on $x$ is periodic or continuous in
$x/(PX)$, with an equicontinuous family for the latter factors.
In particular the support restrictions for the translations
are independent of $x$.

\subsection{Separating the two sets of differences}

Consider the polynomial in $p,v,\mathbf u$
\[
          (h/X)^s X^{-b}
              \sum_{j\in I,E\subset S}(-1)^{|E|}t_j c_{j,E}^b,
                         \qquad b=l+a,\qquad 0\le a<r .
\]
Its coefficient of $p^a\prod_{i\in S}u_i$ is
\[
        (-1)^l\frac{b!}{a!}(h/X)^s X^{-b}
            \sum_{j\in I}t_j h_j^a\prod_{i\in S}(h_j-h_i).
\]
For some $a$ the modulus of this coefficient tends to
infinity after extraction. Divide the polynomial by its
largest coefficient in modulus and take a nonzero coefficientwise
limit. We can and do take this subsequence before selecting
$P$, since the polynomial does not depend on $P$.
This extraction may also precede the limiting law in
Section~\ref{sec:dilations}. The zeros of the limit polynomial on the integer box have
proportion $O(1/P)$, by induction on the variables using
the one-variable bound for the number of roots.

Fix a point off these zeros and collect equal shifts $c_{j,E}$
into $c_1,\ldots,c_N$ with combined signed heights $T_d$.
Then
\begin{equation}\label{eq:remainingmoment}
      B_0=\max_{0\le b'<N}X^{-b'}
                 \left|\sum_{d=1}^N T_dc_d^{b'}\right|,
                          \qquad B_0(h/X)^s\to\infty .
\end{equation}
Indeed, the value of the polynomial before division diverges
in modulus. For $b\ge N$ use the recurrence for powers of the
fixed shifts from $\prod_d(T-c_d)$ to express their $b$-th
powers in lower orders. The additional powers of $X^{-1}$
only reduce the coefficients.

Write $v_*=x/X$. Up to a constant,
$B_0^{-1}\sum_d T_d\log(Xv_*+c_d)$ has expansion
\begin{equation}\label{eq:secondtaylor}
             b_0\log v_*+\sum_{1\le j<N}
               \frac{(-1)^{j-1} b_j}{j v_*^j}+O_P(X^{-1}),
                   \qquad \max_j|b_j|=1 ,
\end{equation}
in every fixed number of derivatives, on a compact subinterval
of $(0,\infty)$ containing the relevant arguments, by
\eqref{eq:taylor}. The remaining sum over $\epsilon$ in
\eqref{eq:expansion} is a mixed difference. Discard
$|y_i+w_i|\le\eta h$ in any step coordinate with total cost
$O_{s,w_0}(\eta)+o(1)$ in the average for fixed $P$, since
the sieve is now bounded. Divide the phase by
\[
                         B_0\prod_{i=1}^s\frac{y_i+w_i}{X}.
\]
It tends to infinity in modulus by \eqref{eq:remainingmoment}
and is bounded by a fixed power of $X$. By the integral
formula for mixed differences, the quotient, up to an
additive constant, is $(-1)^s$ times the $s$-th derivative
of the main term of \eqref{eq:secondtaylor} plus $o(1)$ in
every fixed number of derivatives. Indeed $Ph=o(X)$ for
fixed $P$. The convention of an empty product gives the
same statement for $s=0$.

The proof of Lemma~\ref{lem:osc} now applies to the sum
in $x$. To see the uniformity in the retained steps,
at each order $d\ge1$ the derivative of the new main term
is $v_*^{-s-d}$ times a polynomial in $1/v_*$ of degree
$<N$ with coefficient norm bounded below. For divisors
of modulus at most $X^{1/4}$ use the integral comparison
and compactness of coefficients, with convergence in two
derivatives after extraction. For the rest take $d$ large
enough and use one of the orders $d,\ldots,d+N-1$ on each
of boundedly many pieces as in that lemma. Both estimates
give $o(1)$ after averaging in $x$ on fixed classes with
continuous weights. The primed copy is independent of $x$.

First let $X$ tend to infinity and then $\eta$ to zero.
The exceptional polynomial zeros contribute $O_{w_0}(1/P)$
with the sieve fixed. Letting $P$ tend to infinity contradicts
the lower bound, completing the proof of
Proposition~\ref{prop:eliminate}.

\section{Fitting the heights at the remaining sites}\label{sec:completion}

We prove Theorem~\ref{thm:inverse} and the necessity statements
in Theorems~\ref{thm:choice} and~\ref{thm:short}. We use
$s=0$, $Q=1$ for the global interval problem. For the other
two global tests the detection theorem
\cite[Theorem 1.3]{M} gives a large sum on a bounded-step
progression. Indeed one of the cells of the fixed finite
partition there must carry such a sum once the approximation
error is small enough. Absorb the progression restriction
in $\psi$. The interval case itself has step one.

The bound on the mean absolute value used in
\eqref{eq:loss} also gives \eqref{eq:local} on a subsequence.
Extract limits of all values at fixed prime powers.
For a fixed prime remove the points where a valuation
exceeds a large fixed constant. Their density can be made
arbitrarily small by counting in residue classes. If every
remaining valuation pattern attained at an integer away
from roots has zero limiting product then the lower bound
is impossible, since $y_*\to\infty$. This proves
\eqref{eq:local} at each prime on the same subsequence.

Separate fast and slow thresholds by extraction. Use
Lemma~\ref{lem:fast} and Section~\ref{sec:formulas} to
obtain \eqref{eq:fastpair}, hence \eqref{eq:positive}
at every fast site, and to leave only explicit powers
there. With $S$ the slow sites, $I$ the fast sites,
$l=|S|$, $r=|I|$, we have \eqref{eq:annihilator} if
$r\ge1$, by Proposition~\ref{prop:eliminate}. When $l=0$
this is the required moment bound. Suppose henceforth
that $l>0$ and order the slow sites so that the last one,
denoted $i_0$, has $y_{i_0}=y_*$.

\subsection{One product constraint}

We will use just \eqref{eq:productcondition} with a primitive
character $\chi$ of bounded conductor and $|\tau|\ll Q^s$.
In the global case this follows from
\cite[Theorem 1.1]{M} since $y_*\le L^C$ for some fixed $C$.
The factor $h$ is absorbed in the arbitrary disk weight.

When $s\ge1$ and $Q$ is bounded, some interval of length
comparable to $X$ has norm bounded below. For $s=1$ use the
interval result directly. For $s\ge2$ we claim the norm
on $J_X$ is bounded below. Extend by zero to a cyclic group
of order between $10X$ and $20X$, so that the supported
cubes lift and both norm normalizations change by bounded
factors. The interval indicator can be approximated in mean
absolute value by a disk-valued trigonometric polynomial
of bounded Fourier cost to any fixed precision. For instance,
convolve the corresponding arc on the circle with a Fej\'er
kernel of large fixed order and restrict to the grid.
The boundary losses are uniform in the endpoints. In
$U^s$ the error after multiplication by $A$ is small by
retaining one vertex. Multiplication by each character
preserves the group norm, so the triangle inequality
proves the claim. We may again apply \cite[Theorem 1.1]{M}.

We recall also that for arbitrary phases $\phi(p)$ and
$N\to\infty$ there is $u\in[N^{1/4},N^{1/2}]$ with
\begin{equation}\label{eq:fit}
       \sum_{p\le Z_N}\frac{|\phi(p)-p^{iu}|^2}p=o(1),
           \qquad Z_N=\frac{\log N}{\lceil(\log\log N)^2\rceil^2}.
\end{equation}
See \cite[(13.3)]{M}, using the resonance method of
\cite{Sound}. Uniformity follows by averaging against the
squared modulus of
$\prod_{p\le Z_N}\sum_{0\le a<d}\ov{\phi(p)}^a p^{iau}$
with $d=\lceil(\log\log N)^2\rceil$. The indices and number
of terms are $N^{o(1)}$, so integration gives
$\E p^{iu}=(1-1/d)\phi(p)+O(N^{-1/2+o(1)})$ from the diagonal
pairs, and the expected cost tends to zero.

If $y_*\le(\log(2Q))^C$ then $Q\to\infty$. Use
\eqref{eq:fit} with $N=Q$, $\phi(p)=\prod_j\ph(f_j(p))$,
$\tau=u$ and $\chi=1$. Above $Z_Q$ up to $y_*$ the
reciprocal mass is $O_C(1)$ by Mertens' theorem.
The difference in modulus costs $O(1)$ by \eqref{eq:loss}
and telescoping. This proves \eqref{eq:productcondition}
in the third range of Theorem~\ref{thm:short}. Under
\eqref{eq:window}, every slow threshold is at most a fixed
power of $\log(2Q)$, giving the stated consequence.

\subsection{Prescribing the first moments}

Choose primitive characters of bounded conductors at the
slow sites so that $\prod_j\chi_j=\chi$ off all conductors.
For instance assign the primitive representative of
$\chi\prod_{j\in I}\ov{\chi_j}$ to $i_0$ and use trivial
characters at the other slow sites. Complete the real
heights by solving
\begin{equation}\label{eq:first}
       \sum_{i\in S}t_i\beta_i^b+\sum_{j\in I}t_j\beta_j^b
                         =\tau\ind_{b=0}\qquad(0\le b<l).
\end{equation}
This Vandermonde system is invertible by \eqref{eq:forms}.
For $l\le b<k$, divide $T^b$ by $D_S(T)$.
The remainder contributes $O(Q^s)$ by \eqref{eq:first},
and the quotient terms $D_S(T)T^a$, $a\le b-l$, contribute
$O(X^{l+a}Q^s)$ each by \eqref{eq:annihilator}.
Thus $\bB(\bft)\ll Q^s$ already. This argument includes the
case $r=0$, when there is no division to perform.

For $i\in S$ put
\[
          \phi_i(p)=\ph(f_i(p))\ov{\chi_i(p)}p^{-it_i}
\]
off the conductors, with arbitrary phases at the exceptional
primes. The product of these phases up to $y_*$ is at bounded
distance from one. Indeed remove the moduli at cost bounded
by \eqref{eq:loss}, and use \eqref{eq:productcondition},
\eqref{eq:first} at $b=0$ and \eqref{eq:fastpair}, with
the triangle inequality for unit phases.

For $i\in S\setminus\{i_0\}$ choose $u_i$ by \eqref{eq:fit}
at $N=X$ with phases $\phi_i$, and put
$u_{i_0}=-\sum_{i\in S\setminus\{i_0\}}u_i$.
Then
\[
           \sum_{p\le y_i}\frac{|\phi_i(p)-p^{iu_i}|^2}p
                                             \ll1\qquad(i\in S).
\]
Up to $Z_X$ the assertion at $i_0$ follows by the product
estimate since its own threshold is the smallest one.
Above $Z_X$ the reciprocal mass through \emph{each} slow
threshold is bounded. Restore the moduli by \eqref{eq:loss}
and replace $t_i$ by $t_i+u_i$. This gives the required
distance bounds. The sum of the heights is unchanged and
the other normalized moments change by $O(X^{-1/2})$.
At every slow site Theorem~\ref{thm:margin}(2) and
\eqref{eq:loss} give \eqref{eq:positive}, as required.

The sequential proofs give uniform bounds. Otherwise take
a sequence on which no choice works with bounds tending to
infinity arbitrarily slowly, also requiring the divergent
parameters to tend to infinity. Extract the regimes used
in the proof on that sequence. The resulting finite bounds
and positive lower bounds on a further subsequence contradict
the choice of the sequence. This also explains why no
classification of thresholds is needed in the statement
of the global theorem.

\section{Choosing the weights}\label{sec:weights}

We prove sufficiency in Theorems~\ref{thm:choice}
and~\ref{thm:short}, first allowing the progression in the
global sum. The point is to choose weights for which the
\emph{entire} function at each site is multiplicative.
We can then use a formula at threshold $X$, even when
several of the original thresholds are slow.

\subsection{Preserving the scalar under a change of cutoff}

Extract a subsequence on which the characters are fixed
and every $\log y_j/L$ has a limit. At one site omit the
index and take $z$ as in \eqref{eq:margin}. By
Proposition~\ref{prop:finite}, \eqref{eq:positive} gives
a choice in \eqref{eq:twists} with $|m_z|\gg1$ from a
fixed finite list of $\theta$. When $\log y=o(L)$ use
$\theta=0$ by Theorem~\ref{thm:margin}(2). Thus
\[
          T=t+\delta',\qquad \delta'=\theta/\log y=O(1/L).
\]
We have \eqref{eq:loss}. Indeed the distance bound controls
the first sum and $\cA$ is at most the mean of $h\circ R_y$,
so the variance argument in the proof of
Lemma~\ref{lem:fast} gives the second. With $F$ from
\eqref{eq:reading} and this $B$ it follows that
\begin{equation}\label{eq:whole}
                   \cD(F,\chi n^{iT};X)\ll1.
\end{equation}
Below $y$ the change of height costs $O(1)$ since
$\sum_{p\le y}(\log p)^2/p\ll(\log y)^2$, and above $y$
the cost is exactly the second sum in \eqref{eq:loss}.

Put $K(n)=F(n)\ov{\Theta(n)}n^{-iT}$ and
$z'=\exp(L^{1/3})$. Then
\begin{align}
       m_z
        &=X^{i\delta'}\frac1X\sum_{n\le X}K(R_z(n))+o(1)\notag\\
        &=X^{i\delta'} E_{z'}(K\circ R_z)
                  \frac1X\sum_{n\le X}K(R_{z'}(n))+o(1).
                                                          \label{eq:rebase}
\end{align}
The exact phase in the first line before approximation
is $R_z(n)^{i\delta'}$. The mean of $\log(X/n)+\log S_z(n)$ is $O(1+\log z)$
by counting multiples. Hence the replacement costs
$O(|\delta'|(1+\log z))=o(1)$. For the second
line use Lemma~\ref{lem:small} with \eqref{eq:whole} and
$z'\ge z$. The Euler product has modulus at most one.
Thus the mean in the last line has modulus bounded below.
This is precisely the scalar for $F$ at threshold $X$
in \cite[Theorems 4.1 and 7.2]{E}, taking $F$ also as
the weight on that new cofactor. Since $z'$ contains all
prime factors of the conductor, the extension of the
character at those primes does not affect the scalar or
the model.

\subsection{A class of positive mass}

Return to all sites and write
\[
          P'(v)=\prod_j \Theta_j(L_j(v))
                             K_j(S_{z'}(L_j(v))),\qquad
          \widetilde\Phi(x)=\sum_j T_j\log L_j(x).
\]
We will use the local computation of \cite[Section 7]{P}.
Take a fixed finite set $E$ of primes containing those up to
$10k$, the prime divisors of the conductors and slopes and
those of all $a_i b_j-a_j b_i$, $i\ne j$. Write $\chi_{j,p}$
for the unit characters in \eqref{eq:theta}, allowing trivial
ones. At $p\in E$ the local integrand of $P'$ is
\begin{equation}\label{eq:unit}
      \prod_j f_j(p^{v_j})\eta_{j,p}^{v_j}\chi_{j,p}(u_j),
 \quad \eta_{j,p}=\ov{\Theta_j(p)}p^{-iT_j},\quad
      v_j=v_p(L_j(v)),\quad u_j=p^{-v_j}L_j(v).
\end{equation}
Here $p\le\min(y_*,z')$ eventually. Near the point $n_p$
in \eqref{eq:local} a fixed class fixes all valuations
and unit character values. Thus the integral restricted
to that class has modulus bounded below.

For $p\notin E$, $p\le z'$, let $C_p$ be the unrestricted
local integral. The divisibilities are disjoint, and
valuation at least two costs $O_k(p^{-2})$ in total.
Consequently
\begin{equation}\label{eq:logprod}
       \log|C_p|=
        -\frac1p\sum_j(1-\Re(F_j(p)\ov{\chi_j(p)}p^{-iT_j}))
                      +O_k(p^{-2}).
\end{equation}
Indeed $|1-C_p|\le2k/p$ and the term of order $1/p$
comes from valuation one. By \eqref{eq:whole} the product
of these moduli is bounded below. Combining the specified
classes by the Chinese remainder theorem, we have proved
\begin{equation}\label{eq:class}
         \left|\int_{\bZ}\ind_{v\equiv b\bmod m}P'(v)\dd v\right|
                                                    \gg1
\end{equation}
for fixed $b,m$.

\subsection{The real factor}

Write $\mathbf T=(T_1,\ldots,T_k)$. We still have
$\bB(\mathbf T)\ll Q^s$ with $Q=1$ in the global problem,
and $|T_j|\ll X^{k-1}Q^s$ by Vandermonde. The expansion
\eqref{eq:taylor} gives
\[
           \sup_{1\le v\le 2+2/X}
                 \left|\frac{\dd^a}{\dd v^a}\widetilde\Phi(Xv)\right|
                      \ll_a Q^s \qquad(a\ge1).
\]
In the global case choose a fixed subinterval of $[1,2]$
short enough that the real exponential there has normalized
integral of modulus bounded below. Use
\cite[Theorem 4.1]{E} with the new multiplicative functions
$F_j$ at threshold $X$ and the class in \eqref{eq:class}.
The scalar bounds from \eqref{eq:rebase}, the class integral
and the real integral give a sum of modulus $\gg X$ on
the corresponding progression. Such a sum implies
$\|A\|_{U^s(J_X)}\gg1$ for every fixed $s\ge2$. Use the
interval approximation in Section~\ref{sec:completion}
on a cyclic group of size comparable to $X$ and divisible
by $m$. The class indicator has Fourier cost one and any
Fourier coefficient is controlled by $U^2$, hence by $U^s$.
This proves the equivalence in Theorem~\ref{thm:choice}.

For the local problem let $s\ge2$. The same Fourier bound
on $\bZ$ gives $\|P'\|_{U^s(\bZ)}\gg1$ by \eqref{eq:class}.
On any real interval $[b,b+H]$ associated to a block in
$J_X$, put $x=b+Hv$. The $s$-th derivative of the phase
in $v$ is bounded since $(H/X)^s Q^s\ll1$. Subtract its
Taylor polynomial through degree $s-1$ at zero. The cube
norm is unchanged, and the remaining phase and first
derivative are bounded uniformly on $[0,1]$. The exponentials
are relatively compact in the uniform norm and every limit
has modulus one. Their $U^s$ norms are therefore bounded
below. Indeed the norm is continuous, and any nonzero
continuous function on the interval has a nonzero Fourier
coefficient after extension by zero to a circle of length
ten. Supported cubes lift to the interval and the group
bound applies again.

Apply \cite[Theorem 7.2]{E} to the $F_j$ with threshold
$X$. At every $x\in J_X$ take a block of length $H$
containing $x$. The profile is bounded below there, so
the averaged error estimate and \eqref{eq:rebase} give
$\cN_{s,H}(A)\gg1$. This proves sufficiency in
Theorem~\ref{thm:short}.

\section{Two slow thresholds}\label{sec:resonance}

There are two ways in which the freedom at two slow sites
matters. It can remove the progression restriction in the
existence theorem. It can also invalidate a formula with
prescribed parameters.

\subsection{The whole interval in the existence theorem}

Take distinct slow sites $a,b$. Here $Q=1$. We use the
construction of Section~\ref{sec:weights}, with $\theta=0$
at these two sites. The idea is to change their twists by
opposite amounts, first of size $O(X)$ to adjust the real
integral and then of size $O(\sqrt X)$ to fit the prime
values again. In the latter step we can prescribe the
local multipliers at the finitely many primes in $E$.

Extract limits of the normalized moments
$M_d=\lim X^{-d}\sum_j T_j\beta_j^d$ for $0\le d<k$.
Up to constants of modulus one, the real exponentials
on the rescaled interval converge uniformly to
\[
       G(v)=\exp\left(iM_0\log v+
                  i\sum_{1\le d<k}\frac{(-1)^{d-1}M_d}{d v^d}\right)
                       \qquad(1\le v\le2).
\]
Adding $\lambda X$ at $a$ and subtracting it at $b$ multiplies
this limit by $\exp(i\lambda(\beta_a-\beta_b)/v)$.
For some fixed real $\lambda$ the new integral on $[1,2]$
is nonzero. Otherwise Fourier uniqueness after the change
$v\mapsto 1/v$ would give $G=0$ almost everywhere.
Further opposite corrections of size $O(\sqrt X)$ leave
the new limit unchanged up to a constant phase.

For $p\in E$ take limits in the original \eqref{eq:unit}
by extraction of all fixed prime-power values and the
finitely many phase parameters. The limiting integrand
is a nonzero constant in a neighborhood of $n_p$.
As in \cite[Section 7]{P}, its unrestricted integral becomes
nonzero after multiplication by a suitable
\begin{equation}\label{eq:unitratio}
               \alpha_p^{v_a-v_b}\,\xi_p(u_a/u_b),
\end{equation}
where $\alpha_p\in\T$ and $\xi_p$ is a finite conductor
character of $\Z_p^\times$. In fact $L_a/L_b$ has a
continuous rational inverse near the specified image,
since the determinant is nonzero. Restricting its valuation
to a point and its unit part to a small enough class
cuts out a positive-measure set inside the neighborhood.
The restricted integral is nonzero. Expand the two
restrictions by Fourier inversion on $\Z$ and on a finite
unit group, respectively. Fubini gives \eqref{eq:unitratio}.

Set $\alpha_p=1$ elsewhere and put
$\Xi(n)=\prod_{p\in E}\xi_p(n/p^{v_p(n)})$.
Multiply $\Theta_a$ by $\Xi$ and $\Theta_b$ by $\ov\Xi$,
using the induced primitive characters. By \eqref{eq:fit}
choose $u\in[X^{1/4},X^{1/2}]$ for the phases
\[
                       p^{-i\lambda X}\ov{\Xi(p)\alpha_p}.
\]
Change the heights at $a,b$ by $\lambda X+u$ and
$-\lambda X-u$, respectively. Then the new value of
$\eta_{a,p}$ at each $p\in E$ is the original one times
$\alpha_p+o(1)$, and the inverse change holds at $b$.
This realizes \eqref{eq:unitratio} in the limit. All
unrestricted local integrals at $E$ now have moduli bounded
below by dominated convergence. Off $E$ the distance
between the old and new twists up to the slow thresholds
is bounded by \eqref{eq:fit} and the bounded reciprocal
mass above $Z_X$. The normalized moments remain bounded
since the sum of the heights is unchanged.

Keep all other sites as before. The two adjusted sites
again have scalar lower bounds by \eqref{eq:loss},
Theorem~\ref{thm:margin}(2) and \eqref{eq:rebase}.
Hence \eqref{eq:logprod} and \cite[Theorem 4.1]{E} give
a large sum on all of $J_X$, finishing the proof of
Theorem~\ref{thm:choice}.

\subsection{Failure for prescribed twists}

The next example is unconditional. Take $n,n+1$,
$f_j=h_j=\psi=1$, with any $y_1,y_2\to\infty$ bounded
by $L^C$ for fixed $C$. Use the trivial candidate pairs
$(1,0)$ in \eqref{eq:formula}. We show that both scalars
can be $o(1)$ while the actual sum has modulus $\gg_C X$.

Choose $t$ by \eqref{eq:fit} with $N=X$ and $\phi(p)=1$
and use $B_1(d)=d^{it}$, $B_2(d)=d^{-it}$. The product
on $J_X$ is, uniformly up to $o(1)$,
\begin{equation}\label{eq:two}
                   S_{y_1}(n)^{-it} S_{y_2}(n+1)^{it},
\end{equation}
since $t\le\sqrt X$. Its mean is the Haar mean up to $o(1)$.
For detail, expand each factor as
$\sum_{d\mid m}b(d)$, $m=n$ or $n+1$, with multiplicative
coefficients supported on the respective smooth numbers,
$|b(p^e)|\le2$ for $e\ge1$. This follows by taking successive
differences of the values at the powers. Write
$Y=\max(y_1,y_2)$ and $\sigma=1/\log Y$. For one factor,
under Haar measure or on the integer interval,
\[
        \E_m\left(\sum_{d\mid m}|b(d)|d^\sigma\right)^2
            \ll\prod_{p\le Y}
                 \left(1+\sum_{e\ge1}\frac{(1+2e)^2p^{2e\sigma}}{p^e}
                       \right)
            \ll(\log Y)^{O(1)}.
\]
Indeed the probability of divisibility by a given least
common multiple is at most a constant times its reciprocal.
The terms of index $e\ge2$ are summable uniformly for large
$Y$ since $\sigma\to0$, and $p^\sigma\le\exp(1)$ for $p\le Y$. Thus truncating both divisors
at $X^{1/8}$ costs $o(1)$ by Cauchy--Schwarz and the factor
$X^{-\sigma/8}$. For the remaining pairs the discrepancy
per congruence is $O(1/X)$ and each coefficient is at most
the divisor function in modulus. This proves the mean
comparison.

Each fixed prime factor of the Haar mean tends to one by
\eqref{eq:fit}. At $p>20$ the logarithm of its modulus is
\[
     -(\ind_{p\le y_1}+\ind_{p\le y_2})(1-\Re p^{it})/p+O(p^{-2})
\]
by the disjointness of the two roots. The sum of losses
is bounded by \eqref{eq:fit} and Mertens' theorem above
$Z_X$, proving the claimed lower bound.

For either trivial candidate the scalar is just the mean
of $R_{y_j}(m)^{\pm it}$ up to $X$, independent of the
small cutoff. Expand the smooth correction to $m^{\pm it}$
as above with the same truncation. For $d\le X^{1/8}$,
comparison with the integral gives
\[
      \frac1X\left|\sum_{\substack{m\le X\\d\mid m}}m^{\pm it}\right|
        \ll\frac1{dt}+\frac{1+tL}{X}.
\]
The total is $o(1)$ after summation, since $t\ge X^{1/4}$
and $\sum_{d\le X^{1/8}}|b(d)|/d\ll(\log Y)^{O(1)}$.
This proves failure of the formula and hence also of
the corresponding global norm approximation at order one.
The opposite heights in this example are invisible to the
two separate scalar tests at zero.

\section{Several directions and a common local test}\label{sec:directions}

For the forms $m,n,m+n$ suppose at all three sites $f$ is
the indicator of the odd integers. Each direction by itself
has a large mean with $h=B=1$. The product is identically
zero. When there are several directions, the moments of
the heights can be tested separately in each of them, but
the residue at a given prime must work in all directions
at once.

Let $\cK\subset\R^d$ be a fixed bounded convex polytope
with nonempty interior. On $\Lambda_X=X\cK\cap\Z^d$ take
pairwise nonproportional integral affine forms with linear
parts strictly positive on $\cK$. Group the forms by parallel
linear parts into classes $g$, writing
\[
   L_j(\mathbf n)=a_j u_g\cdot\mathbf n+b_j,\qquad
   a_j\in\N,\quad u_g\in\Z^d\text{ primitive},\qquad
   \beta_j=b_j/a_j\quad (j\in g).
\]
Within each class the $\beta_j$ are distinct. Use
\eqref{eq:reading} and \eqref{eq:product} with $\psi=1$
and the same thresholds, and average the cubes contained
in $\Lambda_X$. Write $\bB_g$ for \eqref{eq:moments}
restricted to $j\in g$ and $0\le b<|g|$.

\begin{cor}\label{cor:directions}
For each fixed $s\ge2$ there exist weights giving
$\|A\|_{U^s(\Lambda_X)}\gg1$ on a subsequence if and only if
on a common subsequence the following hold.
\begin{enumerate}
\item For each fixed prime $p$ there is a vector
      $\mathbf n_p\in\Z^d$ off the zero sets of the forms
      satisfying \eqref{eq:local} with $\mathbf n_p$ in
      place of $n_p$.
\item There are primitive characters of bounded conductors
      and heights with bounded distances up to the respective
      $y_j$, with $\max_g\bB_g\ll1$ and with
      \eqref{eq:positive}.
\end{enumerate}
Equivalently, with suitable weights one can obtain a sum of
modulus $\gg X^d$ on the intersection of $\Lambda_X$ with a
box and a class of bounded modulus in each coordinate.
One can again take \eqref{eq:twists}.
\end{cor}

\begin{proof}
The reduction to parallel classes is the one of
\cite[proof of Theorem 9.1]{E}. For the earlier setting of
fixed multiplicative functions see \cite[Theorem 1.1]{FHmulti}.
Take intervals $[c_g X,2^{m_g}c_g X)$ with $c_g>0$ and
integers $m_g\ge1$ fixed, containing $u_g\cdot\Lambda_X$.
A large norm implies a large norm of the one-variable product
in each class on its interval, of order
$r=\max(2,2^s G-1)$ with $G$ the number of classes.
Indeed expand the cube in a prime field of size comparable
to $X$ with sufficiently large constant, and approximate
the polytope cutoffs in mean by a bounded combination of
characters at fixed accuracy. This follows by a grid of
boxes with small boundary error and the interval approximation
of Section~\ref{sec:completion}. The form at the base in
a chosen class has linear part nonproportional to the other
$2^sG-1$ forms, including those in its class at other vertices.
Use the Cauchy--Schwarz argument of
Section~\ref{sec:differences} to bound each term by the
stated norm. The character disappears after two differences,
and all supported cubes lift. There are
$\asymp X^{d(s+1)}$ cubes by the nonempty interior.
By the triangle inequality with zero extension, some dyadic
piece $[X',2X')$, $X'=cX$ for fixed $c>0$ after extraction,
therefore has a large norm in that class.

Here one must check the cutoff and the scalar at the changed
base. If $y>X'$ use threshold $X'$ and penalty one,
absorbing the excess and the actual penalty in the arbitrary
weight. Otherwise keep $y$ and $h$. By the necessity already
proved, we get pairs at all sites with the required moment
bounds, since $X'\asymp X$. The upper endpoint of a distance
can be restored to $y$ at cost $o(1)$ by Mertens. The bounds
\eqref{eq:loss} hold with the original $X$ by the same argument
when restoring endpoints, since for $y>X'$ the missing
reciprocal mass above $y$ is also $o(1)$.

On the new base choose a scalar witness by the first paragraph
of Section~\ref{sec:weights}. Its frequency adjustment
$\delta'$ is $O(1/L)$. In terms of the original data consider
the multiplicative function
\[
                  D(n)=g(n)h(R_y(n))R_y(n)^{i\delta'}
\]
with $g(n)$ as in \eqref{eq:margin}. Its mean up to $X'$
is that witness up to $o(1)$. In fact if $y>X'$ the rough
part is identically one there, and the change to the
small cutoff affects a set of density $o(1)$ since the
two cutoffs tend to infinity with ratio tending to one.
We have $\sum_{p\le X}(1-\Re D(p))/p=O(1)$ by \eqref{eq:loss},
the distance bound and $|\delta'|L\ll1$. Lemma~\ref{lem:equi}
at $1$ and $\log X'/\log X$ transfers the scalar lower
bound to $X$. Hence \eqref{eq:positive} holds there.

For the common local test retain one vertex to obtain
a positive lower bound for the mean of $|A|$. Each value
of an affine form has multiplicity $O(X^{d-1})$, by
solving for one coordinate. The same truncation of
valuations as in Section~\ref{sec:completion} proves
the first condition. This step uses the original product.

Conversely take the weights of Section~\ref{sec:weights}.
For the resulting multiplicative functions at threshold
$X$ apply \cite[Theorem 9.1]{E}. It gives the product of
the scalars in \eqref{eq:rebase}, the real integral on
the polytope with arguments $X\mathbf v$, and the Haar
integral on $\bZ^d$, up to $o(1)$ after division by $X^d$.
We may restrict to a fixed box in $\cK$ and a residue class
in every coordinate. The phase has bounded gradient on
$\cK$ by the bounds on $\bB_g$ applied separately, since
the arguments $u_g\cdot\mathbf v$ stay away from zero.
Choose a sufficiently small interior box for the real
integral. For the Haar integral enlarge $E$ in
Section~\ref{sec:weights} to include, for each pair in
different directions, the prime divisors of one nonzero
two-row minor of their linear parts. Also include the
prime divisors of the within-class determinants.
Off $E$ every form hits zero modulo $p$ with probability
$1/p$, and modulo $p^2$ with probability $1/p^2$.
Two hits modulo $p$ are disjoint within a class and have
joint probability $1/p^2$ between classes. Thus
\eqref{eq:logprod} still holds. At $E$ use the common point
$\mathbf n_p$ at each prime to fix the classes. We obtain
the asserted sum. A sum on such a restricted box implies
a large norm by the Fourier argument of
Section~\ref{sec:weights} in each coordinate with zero
extension from $\Lambda_X$. This proves the corollary.
\end{proof}

\section{An unconditional construction}\label{sec:bands}

The use of \cite{E} in Section~\ref{sec:weights} can be
avoided if the loss in distance comes from primes below
a subpower of $X$. For pretentious correlations and their
Euler products compare Klurman \cite[Theorem 1.3]{Klu}
and Klurman and Mangerel \cite[Theorem 1.2]{KM}. Here
the twists can depend on $X$ and can be large even
compared with $X$. We keep the whole real phase until
the last step.

\begin{prop}\label{prop:bands}
Let $\psi=1$. Assume \eqref{eq:local}, bounded conductors
and, writing
\[
       c_j(p)=\begin{cases}
          1-\Re(f_j(p)\ov{\chi_j(p)}p^{-it_j}) & (p\le y_j),\\
          1-h_j(p) & (p>y_j),
       \end{cases}
\]
suppose that for some $Y\to\infty$, $\log Y=o(L)$,
\begin{equation}\label{eq:concentrated}
       \sum_{p\le X}c_j(p)/p\ll1,\qquad
       \sum_{Y<p\le X}c_j(p)/p=o(1)\quad(1\le j\le k).
\end{equation}
Take $B_j(d)=\chi_j(d)d^{it_j}$. With $\bB(\bft)\ll1$ these
weights give a large sum on a progression as in
Theorem~\ref{thm:choice}. With $\bB(\bft)\ll Q^s$, $s\ge2$,
they give $\cN_{s,H}(A)\gg1$. The global conclusion on a
box with residue restrictions holds also in the setting of
Corollary~\ref{cor:directions}, using its common local test
and the bounds on $\bB_g$. These assertions are unconditional.
\end{prop}

For instance if all $y_j=X^{o(1)}$ and $h_j=1$, the distance
bounds alone give \eqref{eq:concentrated} with $Y=\max_j y_j$.
The same holds at these thresholds when the $f_j$ are
fixed and $h_j=|f_j|$, by convergence of
$\sum_p(1-|f_j(p)|)/p$ at each site.

\begin{proof}
The characters take only finitely many values. Enlarge
the exceptional set and the powers defining the residue
restriction to work for all of them. The chosen $F_j$ are multiplicative. Omit the index at
one site and put $K(n)=F(n)\ov{\Theta(n)}n^{-it}$. For a
constant phase $\zeta_X$ depending on the site one has
\begin{equation}\label{eq:concentrate}
    \frac1X\sum_{n\le CX}
      |F(n)-\zeta_X n^{it}\Theta(n)K(S_Y(n))|=o(1)
\end{equation}
for fixed $C\ge1$. Indeed $1-\Re K(p)=c(p)$ for $p>Y$
and the second bound in \eqref{eq:concentrated} extends
to $CX$ by Mertens. Squares of primes above $Y$ cost
$O(1/Y)$. Replacing each remaining $K(p)$ for $p>Y$ by
$\exp(i\Im K(p))$ costs $O(c(p))$ on multiples of $p$
since $|\Im K(p)|^2\le2c(p)$. For $p>X^{1/4}$ the mean
of the sum of absolute imaginary parts at divisors of
$n$ is $o(1)$ by Cauchy--Schwarz and bounded reciprocal
mass. For $Y<p\le X^{1/4}$ the sum of imaginary parts
at those divisors has second moment about
$\sum_{Y<p\le X^{1/4}}\Im K(p)/p$ bounded by
$2\sum_{p>Y,\,p\le X}c(p)/p+O(X^{-1/2})$, using probability
on the prefix and counting pairs. Take the exponential of
$i$ times this center. This proves \eqref{eq:concentrate}.
Bounded multiplicity relative to the uniform measure
on a prefix transfers the estimate to each form.

\subsect{A sieve estimate}
We justify taking the Haar mean of the remaining product
of $\Theta_j K_j(S_Y)$ evaluated at the forms, on any
fixed box dilated by $X$ inside the given domain, also
with a fixed residue restriction. This requires an error
$o(1)$ for every $Y=X^{o(1)}$. An estimate losing even a
fixed power of $\log Y$ in a divisor tail need not suffice.

Take a large fixed $W$ containing the exceptional primes
of Sections~\ref{sec:weights} and~\ref{sec:directions},
including the prime divisors of the fixed modulus.
Cap valuations up to $W$ at a fixed height, with
arbitrarily small mean error both in the box and under
Haar. This gives a bounded periodic factor of fixed period.
At $p>W$ discard the cases of valuation at least two
at total cost $O(1/W)+o(1)$ by counting multiples.
There remains a product of factors $Q_p$ for $W<p\le Y$,
of modulus at most one, depending on the point modulo $p$
and equal to one unless $p$ divides a form, an event of
Haar probability at most $k/p$.

Group these primes in bands
$Y^{2^{-r-1}}<p\le Y^{2^{-r}}$, $r\ge0$. Process the
bands in increasing order of $r$. In band $r$ expand the
product of $1+(Q_p-1)$ through order $m_r-1$, where
$m_r=J+r$ for a fixed positive integer $J$. The error in
this band alone is bounded pointwise by
\[
      2^{m_r}
       \sum_{\substack{D\ \mathrm{in\ band}\ r\\|D|=m_r}}
            \prod_{p\in D}\ind_{p\mid\prod_j L_j},
\]
where $D$ runs over sets of primes. Indeed stop each term
upon selecting the $m_r$-th difference, leaving a product
of modulus at most one. Bound already expanded bands by
the sum of absolute terms. Unprocessed bands cost nothing.

All the resulting bounds, and the fully truncated expansion,
use squarefree products $d$ of size at most
$Y^{\sum_r m_r/2^r}=Y^{2J+2}=X^{o(1)}$. For each band error
the support of primes determines a term, of modulus at most
$2^{\#\{p:p\mid d\}}\le d$ and period $O(d)$ in each coordinate.
Comparing a periodic mean with Haar costs at most a constant
times this bound times $d/X$, by tiling the box. Summing
over $d$ and the $O(1+\log\log Y)$ bands costs $X^{-1+o(1)}$.

Under Haar let $C_1$ bound $2k\sum1/p$ in each band, possible
by Mertens. Independence across primes bounds the mean error
at band $r$ including earlier expansions by
\[
                       \exp(C_1 r)\frac{C_1^{J+r}}{(J+r)!}.
\]
The sum is at most $C_1^J\exp(C_1 e^{C_1})/J!$.
First choose the small-prime accuracy and $W$, then $J$
large, then $X$ large. This proves the sieve estimate.

\subsect{Testing on the actual windows}
Fix the exceptional set $E$ and the residue restriction
as in \eqref{eq:class}, using the common points at $p\in E$.
Only then choose $W$ in the sieve estimate. At primes
$p\le Y$ outside $E$, equation \eqref{eq:logprod} holds with $T_j=t_j$ and
real defects $c_j(p)$. Thus the exact Haar integral
restricted to the chosen class has modulus bounded below,
independently of $W$. The sieve estimate and
\eqref{eq:concentrate} give a large mean of
$A\exp(-i\Phi)$ restricted to that class. In the global
case take a small fixed box within which the real phase
varies by less than half the lower bound, possible by
the moment bounds applied separately in each direction.
This proves the global assertion.

For the local assertion partition $J_X$ into blocks $J$
of lengths between $H$ and $2H$. On any block subtract
the Taylor polynomial of degree $s-1$ of $\Phi$ at the left
endpoint. The remaining exponential has bounded Lipschitz
norm after rescaling to $[0,1]$ as in Section~\ref{sec:weights}.
Approximate it to fixed accuracy $\eps$ by a trigonometric
polynomial of bounded Fourier cost, extending first to a
circle of length ten by linear interpolation.
On the block polynomial modulation of degree $<s$ preserves
$U^s$. The class indicator has Fourier cost one. Hence
\[
   \left|\E_{n\in J}\ind_{n\equiv b\bmod m} A(n)e^{-i\Phi(n)}\right|
                      \le C_\eps\|A\|_{U^s(J)}+\eps .
\]
Indeed each remaining linear modulation also preserves
the interval norm and zero extension to a large enough
cyclic group bounds the mean by this norm up to a constant.
Sum with weights $|J|/|J_X|$ and use the lower bound on the
whole interval. For each $x$ the block containing it is
admissible. Taking $\eps$ sufficiently small gives the result.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
formulating the problems, developing the proofs and examples,
writing the manuscript, checking the sources and carrying
out the internal reviews. These are proposed proofs. No part
is claimed to have been verified and understood by a human.
The new results here have not been formally verified in Lean.

\end{document}